\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[margin=2cm]{geometry}
\usepackage{amsmath,amssymb,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,bookmarksdepth=3,pdfusetitle]{hyperref}

\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\Z}{\mathbb Z}
\newcommand{\cL}{\mathcal L}
\newcommand{\dd}{\mathop{}\!\mathrm{d}}
\DeclareMathOperator{\diver}{div}

\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\sgn}{sgn}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\Lip}{Lip}
\newcommand{\bsb}{\boldsymbol{b}}
\newcommand{\Db}{\mathcal D_{\bsb}}
\newcommand{\BVBloc}{L^1_{\mathrm{loc}}\big((0,T);BV^{\B}_{\mathrm{loc}}(\Omega)\big)}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\supp}{supp}
\allowdisplaybreaks[1]
\newcommand{\step}[1]{\par\smallskip\noindent\emph{#1.}\enspace}
\newcommand{\C}{\mathbb C}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\I}{\mathrm i}
\newcommand{\esssup}{\operatorname*{ess\,sup}}

\newcommand{\B}{\mathbb B}

\title[Renormalization and Lagrangian flows]
  {Renormalization and Lagrangian Flows\\
   for Vector Fields of Bounded Complex-Elliptic Variation}
\hypersetup{pdftitle={Renormalization and Lagrangian Flows for Vector Fields of Bounded Complex-Elliptic Variation},
  pdfkeywords={Continuity equation, renormalization, bounded deformation,
    complex ellipticity, regular Lagrangian flow, singular divergence}}
\author{Jingpeng Wu}
\address{Department of Applied Mathematics, Nanjing Forestry University, Nanjing 210037, China}
\email{jp.wu@njfu.edu.cn}
\date{}
\begin{document}
\raggedbottom
\begin{abstract}

This paper develops a renormalization theory for
time-dependent vector fields of bounded complex-elliptic variation.
More precisely, we assume that $\bsb$ is locally integrable and
that $\B(D_x)\bsb$ is a locally finite Radon measure, where
$\B(D)$ is a homogeneous first-order linear differential operator
with constant coefficients, elliptic over $\C$.

For locally bounded signed densities $w=(w_1,\ldots,w_k)$ with
measure source $\nu=\partial_t w+\diver_x(\bsb w)$, we prove
the sharp estimate
\[
    |\partial_t H(w)+\diver_x(\bsb H(w))|\le\Lip(H)|\nu|
\]
for every Lipschitz map $H$ homogeneous of degree one with
respect to real scalars. When the divergence is locally
integrable we recover the classical renormalization formula.
In particular, this answers Ambrosio's question on renormalization
for vector fields of bounded deformation.

The proof relies on two properties of families of integral
curves with bounded compression. First, we rule out splitting
at any prescribed time. Second, when the initial time is allowed
to vary, we show that for almost every triple of arcs starting
together, two agree on their common interval. We use these
properties to derive the chain rule for signed solutions and
to represent measure-valued sources along a common family of
integral curves. Finally, under additional assumptions, we prove
existence, uniqueness and compactness of regular Lagrangian flows.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents

\section{Introduction}\label{sec:intro}
Let $\Omega\subset\R^d$ be open, $d\ge1$, and let $T>0$.
Given a locally integrable Borel vector field $\bsb$ in
$Q=(0,T)\times\Omega$, we consider the continuity equation
\begin{equation}\label{e:ce}
       \Db w:=\partial_t w+\diver_x(\bsb w)=0
       \qquad\text{in }Q
\end{equation}
and the associated ordinary differential equation
\[
       \dot\gamma(t)=\bsb_t(\gamma(t)),\qquad
       \bsb_t(x)=\bsb(t,x).
\]
Suppose for a moment that the vector field and two solutions
$\rho,w$ of \eqref{e:ce} are smooth. Along each integral curve
the two solutions satisfy the same scalar linear ordinary
differential equation. Hence their ratio $w/\rho$ is constant
wherever $\rho\ne0$. In particular, if $\rho>0$, then
$\rho\beta(w/\rho)$ solves \eqref{e:ce} for every smooth $\beta$.

Does the same conclusion hold for distributional solutions?
Even in the case $\rho=1$, i.e., when $\diver_x\bsb=0$, it is
not clear that $\beta(w)$ solves \eqref{e:ce}. We shall study
this question under assumptions on the spatial derivatives of
$\bsb$ and relate it to the uniqueness of integral curves in
families with bounded compression.

\subsection{Previous results}\label{subsec:related-work}
The link between renormalization and uniqueness of the flow goes
back to the work of DiPerna and Lions \cite{DiPernaLions} on
Sobolev vector fields. They deduced existence, uniqueness and
stability of the flow from the well-posedness of the transport
equation, under suitable bounds on the divergence and on the
growth of $\bsb$ at infinity. The main step in their argument
is the renormalization theorem, i.e., the validity of the chain
rule for distributional solutions. For bounded solutions and
$\bsb\in L^1_{\rm loc}((0,T);W^{1,1}_{\rm loc}(\Omega;\R^d))$
this follows by showing that the commutator of spatial convolution
with the transport operator tends to zero in $L^1_{\rm loc}$.
For other integrability conditions in the incompressible Sobolev
case on the torus see \cite{HuysmansSharpTransport}.

Capuzzo Dolcetta and Perthame
\cite{CapuzzoDolcettaPerthame}
observed that for radial convolution kernels one needs only
local integrability of the symmetric gradient
\[
 E_x\bsb=\tfrac12\big(D_x\bsb+(D_x\bsb)^{\mathsf T}\big),
\]
since the commutator involves only the component of
$\bsb_t(x)-\bsb_t(y)$ parallel to $x-y$.
Ambrosio \cite[Theorem~3.5]{AmbrosioBV} proved renormalization
for vector fields of bounded variation ($BV$) in space with
locally integrable divergence, assuming local integrability in
time of the spatial $BV$ norms. Here one has to rule out a
defect concentrated on the singular part of $D_x\bsb$. By
Alberti's rank one theorem \cite{Alb} the polar of this part
is of the form $a\otimes n$, with $a\cdot n=0$ by the assumption
on the divergence. Ambrosio used this orthogonality to make
the bound on the defect arbitrarily small by varying the
convolution kernel.

Ambrosio \cite[Section~4]{AmbrosioOpen2004} asked whether
these two results could be combined. More precisely, assuming
$\diver_x\bsb\in L^1_{\rm loc}$, does renormalization hold for
vector fields of bounded deformation ($BD$), for which only
$E_x\bsb$ is required to be a measure? Recall that in dimension
$d\ge2$ there is no $L^1$ estimate of the full gradient in terms
of its symmetric part \cite{Ornstein}.

Ambrosio, Crippa and Maniglia \cite[Theorem~5.1]{AmbrosioCrippaManiglia}
proved renormalization for locally bounded fields of special
bounded deformation ($SBD$) with locally integrable divergence by means of
a chain rule for normal traces on the jump set. In $SBD$ this set carries
the whole singular part of the symmetric gradient. For the time-dependent
version with spatial $SBD$ slices and
$\diver_x\bsb\in L^1(0,T;L^\infty_{\rm loc})$ see
\cite[(5.1)--(5.4)]{AmbrosioCrippaManiglia}.

For the uniqueness of the flow, Ambrosio
\cite[Sections~5--6]{AmbrosioBV} showed that it suffices to
consider nonnegative solutions of \eqref{e:ce}. Recall that in
a regular Lagrangian flow the integral curves are selected so
that a bounded initial density remains uniformly bounded in time.
Even if one allows a probability distribution on the curves
starting at each point, comparison for nonnegative solutions
forces this distribution to be a Dirac mass for almost every
initial point. See \cite{ACF2015,ACF2017,AmbrosioCrippaReview}
for this approach and \cite{BouchutCrippa,CrippaDeLellis,Nguyen21}
for direct estimates on the distance between trajectories.

Since the exceptional set may depend on the initial time, this
argument leaves open the possibility that two curves meet at
a later time and then separate. Ambrosio, Bianchini, Renzi and Vitillaro
\cite[Theorem~4.3]{AmbrosioBianchiniRenziVitillaro} showed that,
under a growth condition, uniqueness for nonnegative solutions
implies that any generalized regular Lagrangian flow is
concentrated on a forward non-branching family, i.e., any two
curves in the family coincide from the time they meet.
Their Theorem~5.1 gives well-posedness for
weakly continuous nonnegative solutions in
$L^\infty(0,T;L^1(\R^d)\cap L^\infty(\R^d))$.
The vector field is locally bounded, satisfies the growth
condition and has integrable local spatial $SBD$ norms, with
$\diver_x\bsb_t\ge-\lambda(t)\dd x$ for some $\lambda\in L^1(0,T)$.
They also assumed that $\partial_t\bsb$ is a locally finite
measure on $[0,T)\times\R^d$ and asked whether this last
assumption could be dropped.

The restriction to nonnegative solutions matters here, since
the lower bound on the divergence allows a positive singular
part. Consider, for instance, the example in
\cite[Example~1.1]{AmbrosioBianchiniRenziVitillaro} with a
vector $z\in\R^k$ in place of a scalar. On the line set
\[
     \bsb(x)=\sgn x,\qquad
     w(t,x)=z\,\sgn x\,\mathbf1_{\{|x|<t\}} .
\]
Then $\diver_x\bsb=2\delta_0$ and $\Db w=0$ with zero initial
datum. Indeed, the lines $x=\pm t$ are characteristics and the
flux $\bsb w$ has the same value on both sides of the origin.
For a map $H:\R^k\to\R$ with $H(0)=0$ the same calculation gives
\[
      \Db H(w)=\big(H(z)+H(-z)\big)\dd t\otimes\delta_0 .
\]
Thus $|w|$ need not solve \eqref{e:ce}, and any such $H$
preserving solutions for all these fields must be odd.

Notice that for every $\beta$ the map $(r,s)\mapsto r\beta(s/r)$,
defined to be zero at $r=0$, is odd. In fact, it is homogeneous
of degree one for all real factors.
Suppose now that $\bsb$ is nearly incompressible, i.e., that
\eqref{e:ce} admits a positive density $\rho$ locally bounded
above and away from zero. We can then ask, as at the beginning
of the paper, whether
\[
       \Db w=0\quad\Longrightarrow\quad \Db(\rho\beta(w/\rho))=0
\]
for bounded scalar $w$ and $\beta\in C^1(\R)$. This formulation
avoids multiplying $w$ by the singular part of the divergence.

For bounded $BV$ fields in space-time and $0<c\le\rho\le C$,
Ambrosio, Bouchut and De Lellis
\cite[Conjecture~4.3]{AmbrosioBouchutDeLellis} conjectured this
property in connection with the Keyfitz--Kranzer system and
Bressan's compactness conjecture for flows \cite{Bressan2003}.
For the case of $SBD$ regularity in space-time see
\cite[Theorem~7.9]{AmbrosioDeLellisMaly}. For results in the
class of strongly continuous solutions when the $BV$ norm may
blow up at the initial time see \cite{AmbrosioCrippaFigalliSpinolo}.

Bianchini and Bonicatto \cite{BianchiniBonicatto} proved both
conjectures by reducing the continuity equation to a family
of one-dimensional problems. They constructed an essentially
unique partition into characteristics along which one can
disintegrate both the solution and its source, even when the
latter is a measure. Here $BV$ regularity is required only in
space, with the local norms integrable in time. For an earlier
chain rule along streamlines in the steady planar case see
\cite{BianchiniGusev}. As shown in
\cite[Section~6]{AmbrosioBianchiniRenziVitillaro}, the partition
into characteristics also yields uniqueness for nonnegative
solutions without assuming near incompressibility.

We shall consider these questions for a class of vector fields
which includes $BD$ and for which even the divergence need
not be a measure.

\subsection{Notation and assumptions}\label{subsec:notation}
We write $U\Subset V$ if $\overline U$ is a compact subset of
$V$. In the statements concerning flows, $M$ denotes either
$\R^d$ or the flat torus $\T^d=\R^d/\Z^d$. We denote by $B_r(x)$
the open ball of radius $r$ centered at $x$ for the Euclidean
or the flat distance, and set $B_r=B_r(0)$. We write $\dd x$
for Lebesgue measure, normalized on the torus, and $|E|$ for
the volume of a measurable set $E$. For matrices we use
$A:B=\tr(A^{\mathsf T}B)$, the Frobenius norm $|A|=(A:A)^{1/2}$
and the Euclidean operator norm $\|A\|$. Constants may vary
from line to line.

To treat $BV$ and $BD$ in a common framework we specify which
linear combinations of the spatial derivatives of $\bsb$ are
required to be measures. Let $B:\R^{d\times d}\to V$ be a linear
map into a finite-dimensional Euclidean space. We define the
corresponding differential operator and its symbol by
\[
  \B(D)v=B(Dv),\qquad (Dv)_{ij}=\partial_j v_i,\qquad
  \B(\xi)a=B(a\otimes\xi).
\]
We call $\B$ \emph{real elliptic} if there exists $c>0$ such that
\begin{equation}\label{e:real}
      |\B(\xi)a|\ge c|\xi|\,|a|\qquad(a,\xi\in\R^d).
\end{equation}
We call it \emph{complex elliptic} if the same estimate holds
for $a,\xi\in\C^d$, where we extend $B$ by complex linearity
and use the complex bilinear tensor product. Equivalently, the
kernel of the extension contains no rank-one matrix over $\C$.

For complex elliptic operators we refer to \cite{GR} for
embedding theorems, to \cite{BDG} for boundary traces and to
\cite[Theorem~2.4]{ArroyoSkorobogatova} for one-sided approximate
limits on countably $(d-1)$-rectifiable sets. Unless otherwise
stated, we assume that $\B$ is complex elliptic.

\begin{definition}[Bounded $\B$-variation]\label{def:bd}
We say that $v\in L^1(\Omega;\R^d)$ has bounded $\B$-variation
and write $v\in BV^{\B}(\Omega)$ if the distribution $\B(D)v$
is a finite $V$-valued Radon measure. The norm is
$\|v\|_{L^1(\Omega)}+|\B(D)v|(\Omega)$. We use the subscript
$\mathrm{loc}$ when this condition holds on every relatively compact
open subset. For a Borel vector field $\bsb$ the notation
$\bsb\in\BVBloc$ means that $\bsb_t$ belongs to
$BV^{\B}_{\mathrm{loc}}(\Omega)$ for almost every $t$ and
\begin{equation}\label{eq:strain-hyp}
   \int_I\left(\int_K|\bsb_t|\dd x+
                  |\B(D_x)\bsb_t|(K)\right)\dd t<\infty
       \qquad(I\times K\Subset Q).
\end{equation}
Here $I$ is an interval and $K$ a compact set. We use the same
notation on a flat torus.
\end{definition}

Notice that \eqref{eq:strain-hyp} involves only the norms of the
spatial slices. We require neither differentiability in time nor
strong measurability with values in $BV^\B$. Given a closed
interval $J\subset[0,T]$, we say that \eqref{eq:strain-hyp}
holds on $J$ if the integral is finite with $I=J$ for every
compact $K\subset\Omega$.

In dimension one we always recover the usual space $BV$.
In any dimension the choices $B(A)=A$ and $B(A)=(A+A^{\mathsf T})/2$
give, respectively, $BV$ and $BD$. In both cases we recover
the divergence by taking the trace. Complex ellipticity is
immediate in the first case. In the second, if
$a\odot\xi=(a\otimes\xi+\xi\otimes a)/2=0$ and $\xi_j\ne0$,
the diagonal entry gives $a_j=0$ and column $j$ then gives $a=0$.

For $d\ge3$, taking the trace-free part of $E_x\bsb$ still
gives a complex elliptic operator. Indeed,
$a\odot\xi$ has rank at most two, so it cannot be a nonzero
multiple of the identity. This operator fails the mixing
condition introduced in \cite{SpectorVanSchaftingen} and used
for slicing in \cite[Theorem~1 and Example~10.1]{ArroyoSlicing}.
Moreover, the divergence cannot be recovered as a linear
combination of its components. In Subsection~\ref{subsec:examples-b}
we consider a different projection of the symmetric gradient
which preserves the trace and gives a space strictly larger
than $BD$ even among divergence-free vector fields.

We denote by $\mathcal M_{\rm loc}(Q)$ the space of locally
finite signed Radon measures. We use the same notation for
vector measures when the target space is clear. We write
\[
 \mu=\mu^a\dd t\dd x+\mu^s,\qquad \mu^s\perp\cL^{1+d},\qquad
 \|\mu\|=|\mu|(Q).
\]
Here $\cL^{1+d}$ denotes Lebesgue measure, $|\mu|$ the total
variation of the measure and, in the signed case, $\mu^\pm$
its positive and negative parts.
We write $\mathbf1_E$ for the indicator of $E$ and
$\mu|_E=\mathbf1_E\mu$ for restriction. For a Borel map $F$
we use $F_\#\mu(E)=\mu(F^{-1}(E))$ on relatively compact
Borel sets $E$ whenever $F_\#|\mu|$ is locally finite.

We understand \eqref{e:ce} and its inhomogeneous version in
the sense of distributions. More precisely, writing
$\partial_{\bsb}\varphi=\partial_t\varphi+\bsb\cdot\nabla_x\varphi$
and assuming that $q,\bsb q$ are locally integrable, we say
that $\Db q=\nu$ if
\[
  -\int_Q q\,\partial_{\bsb}\varphi\,\dd t\dd x
   =\int_Q\varphi\,\dd\nu\qquad(\varphi\in C_c^1(Q)).
\]
For vector-valued densities the identity is understood componentwise.
We write $\Db q=g$ when $\nu=g\dd t\dd x$.

\begin{definition}[Nearly incompressible vector field]\label{def:nearly-incompressible}
We call $\bsb$ nearly incompressible in $Q$ if $\Db\rho=0$ for
some $\rho>0$ a.e.\ with $\rho,1/\rho\in L^\infty_{\rm loc}(Q)$.
We call $\rho$ a reference density. The choice $\rho=1$ corresponds
to incompressibility, i.e., $\diver_x\bsb=0$.
\end{definition}

In the results on flows we specify whenever the global bounds
$0<c\le\rho\le C$ are needed, as in
\cite[Definition~4.6]{AmbrosioBianchiniRenziVitillaro}.

\subsection{Renormalization}
Which functions of several signed solutions of the continuity
equation are again solutions? The map $(r,z)\mapsto r\beta(z/r)$,
defined to be zero at $r=0$, suggests the homogeneity condition
in the next theorem. We also allow a measure on the right-hand
side of each equation and estimate the resulting source. We use
the Euclidean norm for the total variation of vector measures.

\begin{theorem}[Chain rule for signed solutions]\label{thm:odd}
Let $\bsb\in\BVBloc$, $w=(w_1,\ldots,w_k)\in L^\infty_{\rm loc}(Q;\R^k)$,
and let $\nu=\Db w$ be a locally finite vector measure.
Let $H:\R^k\to\R^\ell$ be Lipschitz and satisfy
\begin{equation}\label{eq:odd}
         H(\alpha z)=\alpha H(z)\qquad
                   (\alpha\in\R,\ z\in\R^k).
\end{equation}
Then $\Db H(w)$ is a locally finite vector measure and
\begin{equation}\label{eq:odd-bound}
              |\Db H(w)|\le\Lip(H)|\nu| .
\end{equation}
If $\nu=0$, then $\Db H(w)=0$ for every Borel $H$ satisfying
\eqref{eq:odd} for which $|H(w)|(1+|\bsb|)$ is locally integrable.
\end{theorem}

The last assertion gives the following answer to the question
raised at the beginning of the introduction.

\begin{corollary}[Renormalization with a transported density]\label{cor:weighted}
Let $\bsb\in\BVBloc$ and let $\rho,w\in L^\infty_{\rm loc}(Q)$
satisfy $\Db\rho=\Db w=0$. For a Borel function $\beta:\R\to\R$
set $F=\rho\beta(w/\rho)$ where $\rho\ne0$ and $F=0$ elsewhere.
If $|F|(1+|\bsb|)\in L^1_{\rm loc}(Q)$, then
\begin{equation}\label{eq:chain}
                       \Db F=0 .
\end{equation}
\end{corollary}
\begin{proof}
Set $H(r,z)=r\beta(z/r)$ for $r\ne0$ and $H(0,z)=0$.
Since the homogeneity holds also for negative scalars, we can
apply Theorem~\ref{thm:odd} to $(\rho,w)$.
\end{proof}

Notice that $\rho$ may change sign and $w$ need not vanish on
$\{\rho=0\}$. The integrability assumption is automatic if $\beta$
has at most linear growth. If $\rho\ge0$ and $|w|\le M\rho$
locally, we may take any locally bounded Borel function $\beta$.
In particular, setting $w=\rho u$ we recover the usual
renormalization property for bounded solutions of $\Db(\rho u)=0$,
regardless of the values assigned to $u$ on the vacuum set
\cite[Definition~6.16]{AmbrosioBianchiniRenziVitillaro}.

Suppose now that $\diver_x\bsb$ is locally integrable. The
constant density $1$ has source $\diver_x\bsb$. Taking it as
the first of two densities in the divided difference formula
of Proposition~\ref{prop:states}, we obtain the classical
renormalization formula.

\begin{theorem}[Renormalization with integrable divergence]\label{thm:renorm}
Let $\bsb\in \BVBloc$. Suppose that
$\diver_x \bsb,g\in L^1_{\mathrm{loc}}(Q)$ and
$w\in L^\infty_{\mathrm{loc}}(Q)$ satisfies $\Db w=g$.
For every $\beta\in C^1(\R)$ one has
\begin{equation}\label{eq:renorm}
\Db\beta(w)=\beta'(w)g+
\bigl(\beta(w)-w\beta'(w)\bigr)\diver_x \bsb
\qquad\text{in }\mathcal D'(Q).
\end{equation}
\end{theorem}

For $BD$ vector fields the assumption on the divergence only
requires the singular part of $E_x\bsb$ to have zero trace.
In particular, the Cantor part need not vanish. Thus
Theorem~\ref{thm:renorm} answers Ambrosio's question on
renormalization
\cite[Section~4]{AmbrosioOpen2004}.

For the transport equation $\partial_t w+\bsb\cdot\nabla_x w=f$,
with $f\in L^1_{\mathrm{loc}}(Q)$, we set
$\bsb\cdot\nabla_x w=\diver_x(\bsb w)-w\diver_x \bsb$ in distributions.
Taking $g=f+w\diver_x\bsb$ in \eqref{eq:renorm} yields
\[
 \partial_t\beta(w)+\bsb\cdot\nabla_x\beta(w)
 =\Db\beta(w)-\beta(w)\diver_x\bsb
 =\beta'(w)(g-w\diver_x\bsb)=\beta'(w)f .
\]

For the stationary version it suffices to take $\bsb,w,g$
independent of time and to test the identity with the product
of a spatial test function and a time test function of integral one.

\subsection{The Cauchy problem and regular Lagrangian flows}
Let $J\subset[0,T]$ be a nondegenerate closed interval. We equip
$C(J;M)$ with the uniform distance $d_\infty$ and denote by
$\ev_t(\gamma)=\gamma(t)$ the evaluation map. The marginal at
time $t$ of a nonnegative measure $P$ on paths is $(\ev_t)_\#P$.
We say that $P$ has bounded compression if these marginals are
bounded above by $K\dd x$ for all $t\in J$ and some $K<\infty$
independent of time. For measures on tuples of paths we require
the same bound for each component.

\begin{definition}[Cauchy problem]\label{def:cauchy}
Suppose $\bsb$ is integrable on $J\times K$ for every compact
$K\subset M$. A bounded solution of $\Db q=0$ on
$\operatorname{int}(J)\times M$ has datum $f$ at $s\in J$ if
its weak-$*$ continuous representative in $L^\infty(M)$ satisfies
$q_s=f$. Equivalently, for $\varphi\in C_c^1(M)$ and $t\in J$,
\[
 \int_M\varphi(q_t-f)\dd x
 =\int_s^t\!\int_M q_\tau\bsb_\tau\cdot\nabla\varphi\,\dd x\dd\tau .
\]
\end{definition}

Indeed, the pairing with each such $\varphi$ has an integrable
time derivative and hence an absolutely continuous representative
on $J$. By the uniform bound on $q$ and the density of the test
functions in $L^1(M)$, this determines a unique weak-$*$ continuous
representative
\cite[Proposition~2.7]{AmbrosioBianchiniRenziVitillaro}.

An \emph{integral curve} of $\bsb$ on $J$ is an absolutely continuous
path $\gamma\in C(J;M)$ with $\dot\gamma(t)=\bsb_t(\gamma(t))$
for almost every $t$. On the torus the equation is understood in
local lifts.

\begin{definition}[Regular Lagrangian flow]\label{def:rlf}
Fix $s\in J$. A regular Lagrangian flow of $\bsb$ on $J$ starting
at $s$ is a Borel map $x\mapsto X(\cdot,s,x)$ from $M$ to
$C(J;M)$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,nosep]
\item For $\dd x$-almost every $x$, the path $X(\cdot,s,x)$ is an
integral curve of $\bsb$ and $X(s,s,x)=x$.
\item There exists $K<\infty$ such that
$X(t,s,\cdot)_\#\dd x\le K \dd x$ for every $t\in J$.
\end{enumerate}
The least such $K$ is the compression constant $C(X)$.
We call the flow \emph{forward} for $J=[s,T]$ and \emph{two-sided}
when it is defined on $[0,T]$ from the prescribed time $s$.
It is measure preserving if $X(t,s,\cdot)_\#\dd x=\dd x$ for all $t\in J$.
\end{definition}

We write $X_{t,s}=X(t,s,\cdot)$. We identify two flows starting
at $s$ if the corresponding paths coincide for almost every
initial point. By the compression bound and Fubini's theorem,
this definition is independent of the representative of $\bsb$.

On $\R^d$ we use the growth condition of DiPerna and Lions
\cite{DiPernaLions} in the form
\begin{equation}\label{eq:forward-growth}
 \frac{|\bsb(t,x)|}{1+|x|}\le F(t,x)+g(t),\qquad
 0\le F\in L^1((0,T)\times\R^d),\quad 0\le g\in L^1(0,T).
\end{equation}
On the torus no growth condition is needed. We first state the
result for incompressible vector fields.

\begin{corollary}[Incompressible flows and bounded solutions]\label{cor:rlf}
Assume \eqref{eq:strain-hyp} on $[0,T]$ for every compact
$K\subset M$, and $\diver_x\bsb=0$. On $\R^d$ assume also
\eqref{eq:forward-growth}. For every $s\in[0,T]$ there is a
unique two-sided regular Lagrangian flow. It preserves volume
and $X_{t,s}^{-1}=X_{s,t}$ a.e.\ for every $s,t$.
For $f\in L^\infty(M)$ the unique bounded solution with datum
$f$ at $s$ is $w_t=f\circ X_{s,t}$. It belongs to
$C([0,T];L^p_{\rm loc}(M))$ for $1\le p<\infty$ and satisfies
$\|w_t\|_{L^p}=\|f\|_{L^p}$ whenever $f\in L^p(M)$, $1\le p\le\infty$.
\end{corollary}

In Section~\ref{sec:full-flow} we deduce this result from the
corresponding statement for nearly incompressible vector fields
with a reference density bounded above and away from zero
(Corollary~\ref{cor:full-flow}). Under the one-sided lower
bound on the divergence recalled above, Theorem~\ref{thm:one-sided} gives
existence and uniqueness of the forward regular Lagrangian flow
and uniqueness in the class of bounded nonnegative solutions.
This removes the assumption on $\partial_t\bsb$ and answers
the question raised after
\cite[Theorem~5.1]{AmbrosioBianchiniRenziVitillaro}.
We also study the representation of measure-valued sources along
a reference flow and the compactness of families of flows with
uniformly bounded compression.

\subsection{Strategy of the proof}
Consider a measure on pairs of integral curves starting together,
with bounded compression. Among these pairs we select those
which are distinct at a prescribed later time. A logarithmic
estimate shows that the distribution of their last meeting
points in space-time is bounded by a multiple of the singular
part of $|\B(D_x)\bsb|$. This tells us where to rescale the
vector field to study the separation of the curves.

We can restrict attention to a compact set on which the polar
of $\B(D_x)\bsb$ is continuous. After rescaling, the image of
the limiting field under the operator is a fixed vector times
a scalar measure. By complex ellipticity the Fourier transform
of this field is supported on finitely many lines. For each line
we regularize in the orthogonal directions. The convolution
controls the transverse derivatives and ellipticity gives the
derivative along the line. Combining the convolutions gives a
bound on the full variation independent of the angles between
the lines.

To use this observation we have to follow the curves in a moving
ball. The difficulty is that the full gradient of the regularized
vector field need not be bounded in $L^1$ uniformly in the radius.
In Section~\ref{s:scales} we estimate instead the difference of
the gradients at two scales near the set of last meetings. We
let the radii tend to zero with their ratio fixed and obtain a
bound independent of the ratio. Since the time intervals during
which the curves pass from one scale to the next have disjoint
interiors, a telescoping sum gives an estimate on average over
the scales. Only at this point do we let the ratio tend to zero.

In Section~\ref{s:assemble} we apply this argument to pairs of
curves and to triples of arcs starting together. For a triple
we record the first time by which every pair has reached a given
distance. The three pairs need not reach it simultaneously.
The limiting arcs are integral curves of a $BV$ vector field.
Repeating the argument for the full gradient reduces the problem
to the affine case or to a comparison of solutions of a scalar
ordinary differential equation. In Section~\ref{s:triple} we deduce non-branching at
a prescribed initial time. If the initial time varies with the
triple, two of the three arcs still coincide on their overlap
for almost every triple.

Let us explain how these properties enter the chain rule.
In Section~\ref{sec:atlas} we first use optimal transport with
the same logarithmic cost to show that the positive and negative
parts of a density with a measure source also have measure
sources. The main observation is that a common upper bound on
the sources of three densities is also an upper bound on the
source of their median. Indeed, if this failed, the properties
of the arcs would force two of the densities to lie strictly on
the same side of the median along a common arc. Interpolation
by successive medians of linear forms then gives
Theorem~\ref{thm:odd} with the sharp constant.

Applying the chain rule to the graph of $H$ gives a pointwise
description of the source in terms of increments of the map.
The same idea leads to the divided difference formula of
Proposition~\ref{prop:states}. Conversely, by
Proposition~\ref{prop:criterion}, conservation of the spatial
integral of a single nonlinear homogeneous function for all
bounded solutions with compact spatial support already implies
both properties of the arcs. For operators
which recover the divergence by a fixed linear functional,
Theorem~\ref{thm:operator-stability} characterizes complex
ellipticity by the stability of the chain rule under perturbations
preserving this functional.

Finally, we construct a common family of integral curves along
which all the sources can be represented. In
Section~\ref{sec:full-flow} we use this representation to obtain
complete flows. In the proof of compactness we pass to the limit
in the measures on paths, as in the rescaling argument.
Non-branching ensures that the limiting measure is induced by
a flow.

\section{Ellipticity and local estimates}\label{s:scales}

\subsection{A criterion for separation}\label{subsec:criterion}
We shall show that the distribution of the last meeting points
of pairs of integral curves is controlled by the singular part of
$\B(D_x)\bsb$. We recall how to recover this measure from its
spatial slices. Under \eqref{eq:strain-hyp}, with
$\mu_t=\B(D_x)\bsb_t$, we have
\[
       \mu=\B(D_x)\bsb=\dd t\,\mu_t,\qquad
       |\mu|=\dd t\,|\mu_t|.
\]
Indeed, testing first against smooth functions gives weak-$*$
measurability of the slices. On each open set the total
variation is the supremum of a countable family of such pairings.
The second identity follows by disintegration.
Conversely, assume that a constant-coefficient spatial derivative
of a locally integrable field is a locally finite measure. The
time projection of its variation, restricted to any compact
cylinder, is absolutely continuous. To see this, take a countable
dense family of spatial test functions. Each pairing has a
locally integrable density in time, so the measure vanishes
when restricted to a null set of times. Disintegration identifies
the slices with the corresponding distributional derivatives.
We shall use this observation for both $\B(D_x)$ and $\diver_x$.

For the following result we need only real ellipticity. For a unit vector
$w\in V$ consider the set of lines
\begin{equation}\label{e:Sigma}
 \Sigma(w)=\{[\xi]\in\R\mathbf P^{d-1}:
                       w\in\B(\xi)\R^d\}.
\end{equation}
Here $[\xi]$ is the line spanned by $\xi\ne0$. The condition
$\#\Sigma(w)<\infty$ is Borel. Indeed, the set of unit vectors
for which there are at least $k$ distinct lines is a countable
union of compact sets, obtained by requiring the pairwise
distances in projective space to be at least $1/n$.
Compactness follows since the coefficients $a$ satisfying
$\B(\xi)a=w$ with $|\xi|=1$ are bounded by \eqref{e:real}.

\begin{theorem}[Separation of integral curves]\label{t:main}
Suppose that \eqref{e:real} holds, $d\ge2$, and
\begin{equation}\label{e:class}
 \bsb\in L^1((0,T)\times\T^d;\R^d),\qquad
 \mu_t=\B(D_x)\bsb_t,\qquad
 \int_0^T|\mu_t|(\T^d)\dd t<\infty .
\end{equation}
Let $\pi$ be a finite measure on pairs of integral curves with
$X_0=Y_0$ almost surely and $(X_t)_\#\pi,(Y_t)_\#\pi\le L\dd x$
for every $t\in[0,T]$.
On $\{X_T\ne Y_T\}$ let $\tau$ be the last time at which the
two paths coincide. Then
\begin{equation}\label{eq:location}
 \lambda_T=(\tau,X_\tau)_\#(\mathbf1_{\{X_T\ne Y_T\}}\pi)
       \le C_{\B}L\,|\mu^s|,\qquad
 \#\Sigma\left(\frac{\dd\mu}{\dd|\mu|}\right)=\infty
       \quad\lambda_T\text{-a.e.}
\end{equation}
Here $\mu=\dd t\,\mu_t$, and $|\mu^s|$ is extended by zero to
the two time faces.
\end{theorem}

Thus $\lambda_T=0$ whenever $\Sigma(\dd\mu/\dd|\mu|)$ is
finite $|\mu^s|$-a.e. No uniform bound on the number of directions
is needed. The last meeting time is a Borel function
of the pair, since the existence of a meeting on a closed interval
is a closed condition. The identity $|\mu^s|=\dd t\,|\mu_t^s|$
follows by disintegration, or by taking a Borel null set carrying
$\mu^s$ and applying Fubini to its sections.

For complex elliptic operators the second condition in
\eqref{eq:location} is impossible, by the following lemma.
The finiteness assertion for nonzero target vectors is contained
in \cite[Theorem~2.3]{ArroyoRabasa2026}. We include a short proof.

\begin{lemma}\label{t:complex}
If $\B$ is complex elliptic, the set $\Sigma(w)$ is finite
for each unit $w\in V$.
\end{lemma}
\begin{proof}
In $\mathbf P(\C^{d\times d}\times\C)$ consider the projective set
\[
 \{[A:t]:\operatorname{rank} A\le1,\ B(A)=tw\}.
\]
It misses the hyperplane $t=0$ by complex ellipticity. By the
projective dimension theorem \cite[Chapter~I]{Hartshorne}, it is
therefore finite. Each line in $\Sigma(w)$ is the row space of
one of the real matrices in the chart $t=1$.
\end{proof}

For a measure on pairs of curves, \emph{no splitting} means that
almost sure agreement at a prescribed time implies almost sure
agreement on the entire interval. This property is compatible
with the existence of several integral curves through a point.

\begin{corollary}[No splitting]\label{thm:tube-nosplit}
Let $\B$ be complex elliptic and assume \eqref{e:class}.
Let $\pi$ be a finite nonnegative measure on pairs of integral
curves with bounded compression on $[0,T]$. If $X_s=Y_s$
$\pi$-almost surely for some prescribed $s\in[0,T]$, then
$X=Y$ on $[0,T]$ $\pi$-almost surely.
\end{corollary}
\begin{proof}
By Lemma~\ref{t:complex}, $\Sigma(w)$ is finite for every unit
$w$. In dimensions $d\ge2$ we apply Theorem~\ref{t:main} on the
intervals joining the prescribed time to the points of a countable
dense set, reversing time and changing the sign of the field when
necessary. The conclusion follows by continuity of the paths.
For $d=1$, \eqref{e:class} controls $D_x\bsb$. We apply the
two-dimensional result with the vector field $(\bsb(t,x),0)$
and the full gradient, adjoining to both paths the same
independent, uniformly distributed coordinate, constant in time.
\end{proof}

\subsection{Examples beyond bounded deformation}\label{subsec:examples-b}
For $d\ge3$ one can discard a component of the symmetric gradient.
Take $A_0=\operatorname{diag}(1,1,-2,0,\ldots,0)$ and let
$B(A)$ be the orthogonal projection of $(A+A^{\mathsf T})/2$
onto $A_0^\perp$. The trace is unchanged. Since $a\odot\xi$ has
rank at most two, it cannot be a nonzero multiple of $A_0$, even
over $\C$. Thus $\B$ is complex elliptic.

We claim that $BV^\B(\T^d)$ strictly contains $BD(\T^d)$ even
among divergence-free fields. Let $\mathcal P f$ be the rowwise
divergence of a skew-symmetric matrix field. There is no estimate
\[
        \|A_0:D\mathcal P f\|_1\le C\|B(D\mathcal P f)\|_1
\]
for all smooth $f$ compactly supported in a cube. Indeed, by
scaling and the vector form of Ornstein's theorem
\cite[Theorem~1.3]{KirchheimKristensen}, the symbol on the left
would factor linearly through the one on the right. Up to sign,
the symbol of $D\mathcal P$ maps $F$ to $(F\xi)\otimes\xi$.
Given $a\perp\xi$, $\xi\ne0$, take
$F=(a\otimes\xi-\xi\otimes a)/|\xi|^2$. Such $a\otimes\xi$ span
the trace-free matrices, as is seen by taking the off-diagonal
matrix units and $(e_i+e_j)\otimes(e_i-e_j)$ for $i\ne j$.
The factorization would therefore hold on $A_0$, whereas $B(A_0)=0$
and $A_0:A_0>0$.

In pairwise disjoint cubes of the torus we choose $v_j=\mathcal P f_j$
with $\|A_0:Dv_j\|_1=1$ and $\|B(Dv_j)\|_1\le2^{-j}$. By rescaling
about the centers of the cubes so as to preserve the $L^1$ norm
of the derivative, we can also ensure that $\|v_j\|_1\le2^{-j}$.
Then $v=\sum_jv_j$
is divergence free and $\B(D)v\in L^1$. The variation of $A_0:Dv$
on each cube is one, so this distribution cannot be a finite
measure on the torus. Since $A_0$ is symmetric, $v\notin BD$.

The same construction gives a nearly incompressible field with
purely singular divergence.
Write $\B_3$ and $\B_4$ for the operators above in dimensions
three and four, and take the field $v$ just constructed on $\T^3$.
Let $F$ be the Cantor function on $[0,1]$ and extend
$f(s)=1+F(2\min\{s,1-s\})$ periodically. On $\T^3\times\T$ set
\[
  \bsb(x',s)=(v(x'),f(s)),\qquad \rho(x',s)=1/f(s).
\]
The diagonal blocks of $\B_4(D)\bsb$ are $\B_3(D)v\otimes\dd s$
and $\dd x'\otimes Df$, and the other blocks vanish. Thus
$\bsb\in BV^{\B_4}(\T^4)$. If $E\bsb$ were a finite measure,
the pushforward of its upper left block under $(x',s)\mapsto x'$
would give $Ev$ as a finite measure, a contradiction. Since
$\rho\bsb=(v/f,1)$ and $\diver v=0$, we have
\[
  \diver\bsb=\dd x'\otimes Df,\qquad
  \diver(\rho\bsb)=0,\qquad \tfrac12\le\rho\le1 .
\]
Both Jordan parts of $Df$ are nonzero, singular and atomless.
Hence the lower bound in Theorem~\ref{thm:one-sided} fails.
Corollaries~\ref{cor:weighted} and~\ref{cor:full-flow} apply, and
the two-sided flow has compression constant at most two.

\subsection{The elliptic inverse and fields with finitely many directions}\label{subsec:potential}
From now until the end of Section~\ref{s:assemble} we work under
the assumptions of Theorem~\ref{t:main}. In particular, $d\ge2$
and only real ellipticity is assumed. For real $\xi\ne0$ put
\begin{equation}\label{eq:left-inverse}
  \B^\dagger(\xi)=(\B(\xi)^{\mathsf T}\B(\xi))^{-1}\B(\xi)^{\mathsf T},
  \qquad S(\xi)=(2\pi\I)^{-1}\B^\dagger(\xi).
\end{equation}
Thus $\B^\dagger(\xi)\B(\xi)=I$, and $S$ is smooth off the origin and
homogeneous of degree $-1$. With the convention
$\widehat{\partial_j f}=2\pi\I\xi_j\widehat f$ we have
\begin{equation}\label{eq:potential}
  \widehat{\bsb_t}(n)=S(n)\widehat{\mu_t}(n)
  \qquad(n\in\Z^d\setminus\{0\})
\end{equation}
for almost every $t$.

For rigidity results when the symmetric gradient or its trace-free
part has constant polar, see \cite[Theorem~2.10]{DePhilippisRindlerFine}
and \cite[Theorem~1.2]{CarocciaVanGoethem}, respectively. A related
plane wave decomposition is given in
\cite[Lemma~3.7 and Corollary~3.8]{ArroyoRabasa2026}.
The assumption on p.~14 of the latter paper that each complex
characteristic line has a real generator need not hold. Indeed,
on the unit disk the field
$u=e^{x_1}(\cos x_2,\sin x_2)$, a translate of the one in
\cite[Example~2.9]{DePhilippisRindlerFine}, satisfies $Eu=e^{x_1}\cos x_2\,I_2$
with $I_2=(1,\I)\odot(1,-\I)$ but $\det(a\odot\xi)\le0$ for real $a,\xi$.
Our estimate uses only real frequencies and is uniform in the angles
between the lines in \eqref{e:Sigma}.

\begin{lemma}\label{l:tempered}
Put $\omega(y)=(1+|y|)^{-2d-5}$. Suppose that $u\in L^1_{\rm loc}(\R^d;\R^d)$,
$\B(D)u=w\nu$ for a locally finite signed measure $\nu$,
$|w|=1$ and $\#\Sigma(w)\le m$. If the right hand side is finite, then
\begin{equation}\label{eq:fixedpolar}
 \int\omega\dd|Du|\le C_{\B,m}
 \left(\int\omega|u|\dd y+\int\omega\dd|\nu|\right).
\end{equation}
In particular $u\in BV_{\rm loc}$.
\end{lemma}

\begin{proof}
The finiteness assumption implies that both $u$ and $\nu$ are
tempered distributions. Away from the origin we have
\[
 (I-\B(\xi)\B^\dagger(\xi))w\,\widehat\nu=0,\qquad
 \widehat u=S(\xi)w\,\widehat\nu .
\]
Hence $\widehat u$ is supported on the union of the lines in
$\Sigma(w)$ and the origin. If this family of lines is empty, we
may use any single line in the argument below.

For a unit representative $n$ of each line, let $P_n$ be convolution
on $n^\perp$ with a radial Schwartz function whose Fourier transform
is identically one near zero. Use the same kernel in orthonormal
coordinates on all these hyperplanes. Since
$\omega(y+z)\le(1+|z|)^{2d+5}\omega(y)$, Fubini's theorem bounds
$P_n$ on measures with norm $\int\omega\dd|\cdot|$, uniformly in $n$.
Writing $M$ for the sum in parentheses in \eqref{eq:fixedpolar},
all transverse first derivatives of $P_n u$ have norm at most $CM$
by differentiating the kernel. For an orthonormal basis $(e_i)$ of
$n^\perp$, the remaining derivative is
\[
 \partial_n P_n u=\B^\dagger(n)
   \left(w P_n\nu-\sum_i\B(e_i)\partial_{e_i}P_n u\right)
\]
and satisfies the same bound.

The multiplier of $\prod_n(I-P_n)$ vanishes in a neighborhood
of each line, including the origin. Hence $\prod_n(I-P_n)u=0$.
Expanding the product, we express $u$ as a signed sum of terms
obtained by applying one or more of the $P_n$ to $u$. In each
term the first convolution yields the derivative bound, and each
subsequent convolution preserves it up to a multiplicative constant.
\end{proof}

\subsection{Estimates at one scale}\label{subsec:onescale}

By a linear change of time we may assume that $T=1$. We may also
assume that $\pi$ is a probability, rescaling $L$ accordingly
and excluding the trivial case of zero mass. We write $\PP$ and $\E$
for probability and expectation and set
$\|\mu\|=\int_0^1|\mu_t|(\T^d)\dd t$. After a modification on a null
set of times we may assume that \eqref{eq:potential} holds on every
slice. Until the end of the proof of Theorem~\ref{t:main} the
structural constants depend only on $\B$, $d$, the exponent $p$
chosen below and the smoothing kernel.

Fix $1<p<d/(d-1)$. Throughout the paper $\varrho$ denotes
a nonnegative even function in $C_c^\infty(B_1)$
of integral one. Set $\varrho_r(z)=r^{-d}\varrho(z/r)$ and
$\bsb_r=\bsb*_x\varrho_r$, using periodic extensions in space.
Put $R_r=|\bsb-\bsb_r|/r$ and
\begin{equation}\label{e:g}
 g_r(t,c)=1+\int_{\T^d}\frac{r}{(r+\dist(c,x))^{d+1}}\dd|\mu_t|(x).
\end{equation}
For $\dist(c,c')\le Ar$ we have
\begin{equation}\label{e:gint}
 \int g_r\dd t\dd c\le C(1+\|\mu\|),\quad
 r^{-d}|\mu_t|(B_{Ar}(c))+g_r(t,c')\le C_Ag_r(t,c).
\end{equation}
We always take $r\le r_0$ so small that balls of radius $100r$
can be identified with Euclidean balls. We omit the time variable
in purely spatial estimates.

\begin{lemma}\label{l:profile}
For almost every $t$ and all $c$ one has
\begin{align}
 \left\|\frac{\bsb(c+r\,\cdot)-\bsb_r(c)}r-D\bsb_r(c)(\,\cdot\,)\right\|_{L^p(B_{10})}
        &\le C g_r(c),\label{e:profile}\\
 r\sup_{B_{10r}(c)}|D^2 \bsb_r|&\le Cg_r(c),\label{e:second}\\
 \|R_r(c+r\,\cdot)\|_{L^p(B_1)}&\le Cg_r(c).\label{e:tail}
\end{align}
If $\B$ is real elliptic and a family is bounded in $BV^\B$ on
a Euclidean ball, then on each strictly smaller concentric ball
it is relatively compact in $L^1$ and bounded in $L^p$.
\end{lemma}

\begin{proof}
Let $K$ be the periodic kernel with multiplier $S$ and
zero constant mode. We have
\[
 \bsb-\int_{\T^d} \bsb=K*\mu_t,\qquad
 |D^a K(x)|\le C_a\dist(x,0)^{1-d-|a|}\quad (x\ne0).
\]
To see this, decompose $S$ on dyadic annuli. The inverse Fourier
transform of the piece at frequency $2^j$ is $2^{j(d-1)}H(2^j x)$
for a Schwartz function $H$. Periodizing and taking $|a|$ derivatives
gives a bound
$C_{a,N}2^{j(d-1+|a|)}(1+2^j\dist(x,0))^{-N}$ for $j\ge0$.
Summing, and adding the smooth low frequency part, proves the claim. In particular,
\[
      |D^a(K*\varrho_r)(x)|\le C_a(r+\dist(x,0))^{1-d-|a|}.
\]
Near the pole we obtain this bound by differentiating the mollifier.
This proves \eqref{e:second}.

To prove \eqref{e:profile}, we split the measure at distance $24r$
from $c$. For each pole in the inner ball the contribution to the
norm on the left is bounded by $Cr^{-d}$, by the local $L^p$
integrability of $|y|^{1-d}$ after rescaling. For a pole at $x$
outside this ball we expand the kernel to first order about $c$.
Since the mollifier is even, the constant and linear terms cancel.
The remainder is bounded by $Cr/\dist(c,x)^{d+1}$. Integrating
the two bounds proves \eqref{e:profile}.
To obtain \eqref{e:tail} subtract the same affine function from
$\bsb$ and $\bsb_r$ and use \eqref{e:profile} and \eqref{e:second}.
In particular, integrating in $c$ gives $\int R_r\le C\int g_r$.

For the local assertions we multiply the fields by a smooth cutoff
supported in the original ball and equal to one on the smaller
ball. We then regard them as fields on a larger torus. By the
product rule the resulting measures have uniformly bounded total
variation, and the means of the fields are uniformly bounded as
well. The kernel associated with \eqref{eq:left-inverse} on this
torus satisfies $K\in L^p$, which gives the local norm estimate.
Continuity of translations of $K$ in $L^1$ gives a uniform modulus
of continuity under translations and hence relative compactness.
\end{proof}

The following lemma will be used both for rescaled curves and in
the proof of compactness of the flows. Let $J$ be a compact interval,
$M=\R^d$ or $\T^d$, and $d\ge1$. We extend a path defined on
$[\ell,r]\subset J$ by constants to the whole of $J$ and record
the endpoints of its original interval as marks. We allow
$\ell=r$, in which case the path is constant. We say that the path
is active at $t$ if $\ell<t<r$. We use the term \emph{law} for
a finite nonnegative measure on paths, regardless of its mass.
The active marginal of a law $P$ at time $t$ is the marginal
of its restriction to paths active at that time. We say that
the law has bounded active compression if, for some $L<\infty$,
the active marginals satisfy
\begin{equation}\label{eq:active}
   (\ev_t)_\#(\mathbf1_{\{\ell<t<r\}}P)\le L\dd x\qquad
                                  \text{for a.e.\ }t
\end{equation}
or, equivalently, if the occupation measure
$\int\!\int_\ell^r\delta_{(t,\gamma(t))}\dd t\dd P(\gamma)$
is bounded above by $L\dd t\dd x$. In particular, compression
bounds add under concatenation. For fixed $t$ choose a sequence
of times decreasing to it at which the bound holds. By Fatou's lemma we obtain the
bound at $t$ on $\{\ell\le t<r\}$. An increasing sequence
gives the same conclusion on $\{\ell<t\le r\}$.

For weak $L^1$ convergence with uniform control of spatial translations,
see \cite[Proposition~6.5]{ACF2015}. Here the intervals may vary
and compression is required only while the paths are active.

\begin{lemma}[Limits of integral curves]\label{l:limit}
Let $v_j\rightharpoonup v$ weakly in $L^1(J\times D)$ for every
bounded open $D\subset M$ and assume
$\sup_j\int_J\|v_j(t)\|_{BV^\B(D)}\dd t<\infty$.
Let finite measures $P_j$ on marked integral curves of $v_j$
converge narrowly to $P$ for uniform convergence of paths and
convergence of the marks. If \eqref{eq:active} holds uniformly
for $P_j$, then $P$ satisfies the same bound and is concentrated on marked
integral curves of $v$.
\end{lemma}

\begin{proof}
The property of being constant outside the marked interval is
closed under this convergence. The marginal bound passes to the
limit by lower semicontinuity against nonnegative continuous
test functions. For $\phi\in C_c^\infty(M)$ set
$g_j=\nabla\phi\cdot v_j$, $g=\nabla\phi\cdot v$. For fixed
$u<t$ in $J$ we wish to pass to the limit in the identity
\[
 \phi(\gamma(t))-\phi(\gamma(u))
       =\int_{[u,t]\cap[\ell,r]}g_j(s,\gamma(s))\dd s .
\]
If we mollify $g_j$ in space at scale $\varepsilon$, the integral
of the absolute error on the right against the path measure is at most
$L\|g_j-g_j*_x\varrho_\varepsilon\|_1=o(1)$, uniformly in $j$.
Indeed, multiply $v_j$ by a smooth cutoff equal to one near
$\supp\phi$ and periodize if necessary. By the product rule and
the integrated form of \eqref{e:tail}, the mollification error
for these fields is $O(\varepsilon)$ in $L^1$. For $d=1$ we
use the usual $BV$ translation estimate. Commuting multiplication
by $\nabla\phi$ with the convolution gives a further error of
order $O(\varepsilon)$.

For fixed $\varepsilon$ the mollified integrals are uniformly
bounded and converge along every convergent sequence of marked
paths. Indeed, the translated kernels converge uniformly, and
uniform integrability makes the error due to the varying intervals
$o(1)$. With the limiting path and interval fixed we can then use
weak convergence. It follows that the absolute difference between
the two sides of the mollified identity converges uniformly on
compact sets to the corresponding continuous function for
$g*_x\varrho_\varepsilon$. By tightness the integrals of these
differences converge as well. The marginal bound for $P$ allows
us to remove the mollification. It suffices now to consider a
countable dense set of times and countably many cutoffs of local
coordinate functions.
\end{proof}

\subsection{A logarithmic estimate and the measure of last meetings}\label{subsec:meet}
For $D_*=\operatorname{diam}(\T^d)$ and $0<\delta<1$ set
\[
 \ell_\delta=\log(1+D_*/\delta),\qquad
 c_\delta(r)=2\log(1+r/\delta)/\ell_\delta
                     \qquad (0\le r\le D_*).
\]
For each $\delta$ there is a nonnegative $a_\delta$ such that
for almost every $t$ and all $x,y$ outside a common null set depending on $t,\delta$,
\begin{align}
 c_\delta'(\dist(x,y))|\bsb_t(x)-\bsb_t(y)|
 &\le a_\delta(t,x)+a_\delta(t,y),\label{eq:log-cost}\\
 a_\delta\dd t\dd x&\rightharpoonup^* C_{\B}|\mu^s|
         \quad\text{on }[0,1]\times\T^d .\label{eq:log-singular}
\end{align}
Indeed let $K$ be the kernel of Lemma~\ref{l:profile}. For
$D=\dist(x,y)$, $s=\dist(x,z)$, $s'=\dist(y,z)$,
\[
 \frac{|K(x-z)-K(y-z)|}{\delta+D}
 \le C\left(\frac{s^{1-d}}{\delta+s}
                       +\frac{(s')^{1-d}}{\delta+s'}\right).
\]
If $D\ge\min(s,s')/2$, the estimate follows from the size bound
on the kernel and the inequalities $s,s'\le3D$. In the remaining
case we use the gradient bound. We choose smooth functions
$f_\delta\to\mu^a$ in space-time $L^1$, letting the approximation
proceed so slowly that
$\|D_x(K*_xf_\delta)\|_\infty=o(\ell_\delta)$.
Applying the kernel estimate to the remaining measure gives
\eqref{eq:log-cost} with
\[
 a_\delta=\ell_\delta^{-1}\|D_x(K*_xf_\delta)\|_\infty+
       C k_\delta *_x|\mu_t-f_\delta(t,\cdot)\dd x|,\qquad
 k_\delta(z)=\frac{\dist(z,0)^{1-d}}
                  {\ell_\delta(\delta+\dist(z,0))}.
\]
By radial integration $k_\delta\dd z$ converges weakly to a
positive multiple of the unit mass at zero. Since
$|\mu-f_\delta\dd t\dd x|\to|\mu^s|$ in total variation, this
proves \eqref{eq:log-singular}.

On $\{X_1\ne Y_1\}$ set $F_\delta(t)=c_\delta(\dist(X_t,Y_t))/2$.
For any nonnegative smooth $\psi$ on the closed cylinder put
$m(t)=\min\{\psi(t,X_t),\psi(t,Y_t)\}$. We integrate the derivative
of $mF_\delta$ from $\tau$ to $1$. Since $F_\delta\to1$ on
$(\tau,1]$ and $\dot m$ is integrable by compression, dominated
convergence gives
\begin{equation}\label{e:meet}
 \int\psi\dd\lambda_1
  =\lim_{\delta\downarrow0}\E\left[\mathbf1_{\{X_1\ne Y_1\}}
           \int_\tau^1 m(t)\dot F_\delta(t)\dd t\right]
  \le C_{\B} L\int\psi\dd|\mu^s|.
\end{equation}
For the inequality, observe that
$2|\dot F_\delta|\le a_\delta(t,X_t)+a_\delta(t,Y_t)$
by \eqref{eq:log-cost}. Bounding $m$ in each term by the value
of the test function on the corresponding path, we can apply
compression and \eqref{eq:log-singular}. In particular
$\lambda_1$ gives no mass to the initial time.

\subsection{Comparison of two scales}\label{subsec:rescale}
Write $\theta=\dd\mu/\dd|\mu|$, extended to a Borel unit vector
field. Let $K_0$ be a compact space-time Lebesgue null set on
which $\theta$ is continuous and $\#\Sigma(\theta)\le m$.
Take $r_j=2^{-j}\le r_0$ and
$O_j=\{z:\dist(z,K_0)<\varepsilon_j\}$ with $\varepsilon_j\downarrow0$
and $r_j=o(\varepsilon_j)$. Put $A_j=D_x\bsb_{r_j}$. We claim
\begin{equation}\label{e:two}
 \limsup_{j\to\infty}\int_{O_j}|A_{j+h}-A_j|\dd t\dd x\le C
                      \qquad(h=1,2,\ldots),
\end{equation}
where $C$ may also depend on $m$, $\|\mu\|$ and $\|\bsb\|_1$,
but is independent of $h$. We fix the ratio of the radii before
letting both radii tend to zero.

We choose a normalization which suppresses the part of the measure
outside $K_0$ and also controls the motion of the center. Set
$m_t=|\mu_t|+(1+|\bsb_t|)\dd x$ and for $z=(t,c)$ put
\begin{equation}\label{e:inflate}
 G_j(z)=1+\int_{\T^d}
  \frac{r_j(1+\kappa_j\mathbf1_{K_0^c}(t,x))}
       {(r_j+\dist(c,x))^{d+1}}\dd m_t(x).
\end{equation}
We can take $\kappa_j\to\infty$ so slowly that
$\int_{U_j}G_j\dd z\le C$, where $U_j$ is the $2\varepsilon_j$-neighborhood
of $K_0$. Indeed, the integral over $U_j$ of the coefficient of
$\kappa_j$ tends to zero. To see this, apply Fubini's theorem.
For each $(t,x)\notin K_0$ the kernel has uniformly bounded mass
and its integral over the $t$-section of $U_j$ tends to zero.
The assertion follows by dominated convergence with respect to
$\dd t\,m_t$. Since $(1+|\bsb|)\dd t\dd x$ gives no mass to
$K_0$, comparison of the kernel on $B_{r_j}$
with $\varrho_{r_j}$ gives
\begin{equation}\label{e:drift}
 \kappa_j(1+|\bsb_{r_j}(t,c)|)\le C G_j(t,c)
 \qquad\text{for a.e.\ }t\text{ and all }c .
\end{equation}

Extend the slices periodically and set, with $r=r_j$,
\begin{equation}\label{e:uprofile}
 \begin{aligned}
 u_{j,z}(y)&=\frac{\bsb(t,c+ry)-\bsb_r(t,c)-r A_j(z)y}{r G_j(z)},\\
 \sigma_{j,z}(E)&=\frac{|\mu_t|(c+rE)}{r^d G_j(z)}
                   \qquad(E\subset\R^d\text{ Borel}).
 \end{aligned}
\end{equation}
On almost every slice
\begin{align}
 \int\omega |u_{j,z}|\dd y+\int\omega\dd\sigma_{j,z}
       &\le C,\label{e:growth}\\
 \B(D_y)u_{j,z}&=\theta(t,c+r\,\cdot)\sigma_{j,z}
       -\left(\int\varrho(y)\theta(t,c+ry)\dd\sigma_{j,z}(y)\right)\dd y .
       \label{eq:scaled-B}
\end{align}
Indeed $g_r\le G_j$ and
$G_j(t,c+ry)\le(1+|y|)^{d+1}G_j(z)$ by \eqref{e:inflate}.
On $B_1(y_0)$ use \eqref{e:gint} and \eqref{e:profile}
at $c+ry_0$. Replacing the affine approximation there by the
one at $c$ costs at most $C(1+|y_0|)^{d+3}$ after normalization,
by Taylor's formula on the lifted segment and \eqref{e:second}.
This bounds the integral of $|u_{j,z}|$ and the mass of
$\sigma_{j,z}$ on $B_1(y_0)$. Multiply by $\omega(y_0)$ and
integrate, using $\int_{B_1(y)}\omega(y_0)\dd y_0\ge c_d\omega(y)$.
The second identity follows by differentiation. Moreover for
each fixed $R$ and $j$ large,
\begin{equation}\label{e:outside}
 \int_{B_R}\mathbf1_{K_0^c}(t,c+r_jy)\dd\sigma_{j,z}(y)
                 \le C_R/\kappa_j
\end{equation}
directly by \eqref{e:inflate}.

For $h\ge0$ write $D_hu=D(\varrho_{2^{-h}}*u)$. Consider a
sequence $z_j\to z_*\in K_0$ on time slices where the preceding
estimates hold. We claim that for each fixed $h$
\begin{equation}\label{e:fixed-h}
        \limsup_{j\to\infty}\|D_hu_{j,z_j}\|_{L^1(B_6)}\le C_m ,
\end{equation}
where $C_m$ is independent of $h$. Indeed, from any subsequence
we can extract a further subsequence such that
\[
 u_{j,z_j}\to u\quad\text{in }L^1_{\rm loc},\qquad
 \sigma_{j,z_j}\rightharpoonup^*\sigma_0\quad\text{locally},
\]
by Lemma~\ref{l:profile} and \eqref{e:growth}--\eqref{eq:scaled-B}.
On each ball the mass coming from $K_0^c$ tends to zero by
\eqref{e:outside}. On the remaining part of the ball the rescaled
polar $\theta$ converges uniformly to $w=\theta(z_*)$, by continuity
on the compact set. Hence
$\B(D)u=w(\sigma_0-\langle\sigma_0,\varrho\rangle\dd y)$.
The weighted bounds pass to the limit, so Lemma~\ref{l:tempered}
bounds $|Du|(B_7)$ independently of the sequence. For fixed $h$
the norm in \eqref{e:fixed-h} tends along this subsequence to
$\|D_hu\|_{L^1(B_6)}\le |Du|(B_7)$. Only local $L^1$ convergence
is needed. Even in $BD$ approximation by $BV$ fields in the
strong $BD$ norm can fail~\cite{LahtiNguyen}.

By compactness of $K_0$ we can take the supremum over $z\in U_j$
on the same admissible time slices before taking the limit superior.
Subtracting the gradients at the two scales cancels the affine terms,
and we obtain
\[
 G_j(z)(D_hu_{j,z}-D_0u_{j,z})(y)=(A_{j+h}-A_j)(t,c+r_jy).
\]
Integrating the norm over $z\in U_j$ and $y\in B_1$ gives an upper
bound for $|B_1|$ times the integral in \eqref{e:two} for large
$j$, since the smaller neighborhood and all its translates by
these spatial increments lie in the larger one. We conclude by
\eqref{e:fixed-h} and the bound on $\int_{U_j}G_j$.

\section{Separation of integral curves}\label{s:assemble}
We shall use the same rescaling argument for pairs and triples
of curves. In the case of pairs we can follow the curves backwards
beyond their last meeting. For three arcs issuing from a common
point we may have no information before the initial time. This
explains the difference between the conclusions of
Theorems~\ref{t:main} and~\ref{thm:triple}.

\subsection{Two families of curves}\label{s:local}
We work on $[0,1]\times\T^d$ under \eqref{e:real} and \eqref{e:class},
with $d\ge2$. We consider a probability measure on pairs or triples
of integral curves with a marked time $\tau<1$, in either of the
following two cases.
\begin{enumerate}[label=(\roman*),leftmargin=*,itemsep=2pt]
\item Two curves are defined on $[0,1]$. They meet at $\tau$
and are distinct at every later time.
\item Three curves are defined on $[\tau,1]$. They start together
and are pairwise distinct at every later time.
\end{enumerate}
Assume \eqref{eq:active} for each component, with a common constant
$L$. Put $\lambda=(\tau,X^1_\tau)_\#\PP$. The proof of
\eqref{e:meet}, applied to the first two paths, uses only times after
$\tau$. Consequently $\lambda\le CL|\mu^s|$ in either case.

\begin{proposition}\label{p:reduction}
Suppose that $\#\Sigma(\theta)<\infty$ on a set of positive
$\lambda$-measure. Then for some unit $w$ with $\#\Sigma(w)<\infty$
there is a vector field $v$ on $(-1,1)\times B_6$ with uniformly
bounded spatial $BV$ norms and
\begin{equation}\label{eq:rank-limit}
                  \B(D_y)v=w\sigma,\qquad \sigma\ge0 ,
\end{equation}
admitting one of the following families of integral arcs in
$\overline B_4$, of positive finite mass and bounded active compression.
\begin{enumerate}[label=(\alph*),leftmargin=*,itemsep=2pt]
\item Two arcs on a common interval meet in its interior
and are distinct at some later time.
\item Three arcs on a common interval start together and each
pair is distinct at some time.
\end{enumerate}
The intervals and times may depend on the arcs. In case (i) the
conclusion is always (a).
\end{proposition}

\begin{proof}
Since $\lambda\le CL|\mu^s|$, Lusin's theorem and inner regularity
allow us to restrict to meetings in a compact Lebesgue null set
$K_0\Subset(0,1)\times\T^d$ of positive $\lambda$-measure as in
Subsection~\ref{subsec:rescale}.

\step{Passage through the scales}
For $t\ge\tau$ put
\[
 D_{il}(t)=\dist(X^i_t,X^l_t),\qquad
 e(t)=\min_{i<l}\max_{\tau\le q\le t}D_{il}(q).
\]
Thus $e$ is continuous and nondecreasing. Once it reaches $r$,
every pair has been at distance $r$, possibly at different times.
We restrict the measure to a set of positive mass on which $e(1)$
is bounded away from zero. For every sufficiently large $j$ let
$T_j$ be the first time at which $e$ reaches $r_j$. Since
$T_j\downarrow\tau$, the maximum space-time distance of the paths
on $[\tau,T_j]$ from their meeting point tends to zero. By Egorov's
theorem we may restrict the measure further to make this convergence
uniform. We normalize the restriction to a probability, still
denoting the compression bound by $L$. Choose
$\varepsilon_j\downarrow0$ so slowly that $r_j=o(\varepsilon_j)$
and all these path segments lie in the $\varepsilon_j/2$-neighborhood
of $K_0$. As before, $O_j$ is the $\varepsilon_j$-neighborhood of $K_0$.

Set
\begin{equation}\label{e:budget}
 w_j=G_j+|A_j|,\qquad H_j=w_j+R_{r_j},\qquad
 H_j^i(t)=H_j(t,X^i_t).
\end{equation}
For each sufficiently large integer $h$ we have
\begin{equation}\label{e:window}
 \liminf_{j\to\infty}
 \E\left[\int_{T_{j+h}}^{T_j}\sum_i H_j^i(t)\dd t\right]\le C_*
\end{equation}
where $C_*$ may also depend on the new compression bound $L$,
but is independent of $h$. Indeed, by compression the contributions
of $R_{r_j}$ and $G_j$ are bounded by virtue of \eqref{e:tail} and
$\int_{O_j}G_j\le C$. To estimate the contribution of $|A_j|$ we
take $j=kh$ and use a telescoping sum along each path $X$, obtaining
\[
 \sum_{k=1}^N\E\int_{T_{(k+1)h}}^{T_{kh}}|A_{kh}(t,X_t)|\dd t
 \le L\|A_h\|_1+L\sum_{k=1}^{N-1}\int_{O_{kh}}|A_{(k+1)h}-A_{kh}|\dd t\dd x .
\]
Indeed, the intervals of integration have disjoint interiors, so
that at each time, apart from the endpoints, each increment occurs
at most once. By nesting, the path then lies in $O_{kh}$ for the
corresponding increment. Dividing by $N$ and letting $N\to\infty$,
we obtain the claim from \eqref{e:two} with this fixed $h$.

Let $h\to\infty$, choosing $j=j(h)\to\infty$ strictly increasing
with expectation in \eqref{e:window} at most $2C_*$. Fix a small
$\eta>0$. Put $u_0=T_{j+h}$ and let $u_k$ be the first time
the integral of $\sum_i H_j^i$ from $u_0$ reaches $k\eta$, or
$T_j$ if it has not done so by then. These times are Borel.
Set $a_k=e(u_k)/r_j$. We have $a_0=2^{-h}$, whereas
$\PP(a_N=1)\ge1/2$ for $N\eta\ge4C_*$ by Markov's inequality.

Let $k$ be the least index for which $a_k$ does not converge to
zero in probability. Along a subsequence, $a_k\ge\beta$ with
probability bounded away from zero for some fixed $\beta>0$.
Since $a_{k-1}\to0$ in probability, we may also require
$a_{k-1}\le\delta_j$ by taking $\delta_j\downarrow0$ sufficiently
slowly. Put $u=u_{k-1}$, $b=u_k$, $r=r_j$. There are only finitely
many pairs. We can therefore fix a pair attaining the minimum at
$u$ on an event $\mathcal A_j$ whose probability is still bounded
away from zero. After relabeling, we have
\begin{equation}\label{e:rise}
 \max_{\tau\le t\le u}D_{12}(t)\le\delta_j r,\qquad
 \max_{\tau\le t\le b}D_{il}(t)\ge\beta r\quad(i<l),\qquad
 \int_u^b\sum_i H_j^i(t)\dd t\le\eta .
\end{equation}

\step{Choice of a moving ball}
As long as $D_{il}\le r$, \eqref{e:second} gives
\begin{equation}\label{e:compare}
 |\dot D_{il}|\le C H_j^i D_{il}
                   +r\big(R_r(t,X^i_t)+R_r(t,X^l_t)\big).
\end{equation}
Since $R_r\le H_j$, choosing $\eta$ small ensures that any pair at
distance at most $r/2$ at $u$ stays within $r$ up to $b$.
The first two paths reach distance $\beta r$ on $[u,b]$ for
large $j$. By Gronwall's inequality,
\[
 \beta\le e^{C\eta}
 \left(\delta_j+\int_u^b\sum_{i=1}^2 R_r(t,X^i_t)\dd t\right).
\]
Let $p_0>0$ be a lower bound for $\PP(\mathcal A_j)$. Integrating
on $\mathcal A_j$ gives, for large $j$,
\[
 \max_{i=1,2}\E\left[\mathbf1_{\mathcal A_j}
      \int_u^b R_r(t,X^i_t)\dd t\right]
 \ge \tfrac{p_0}{2}\big(\beta e^{-C\eta}-\delta_j\big)\ge c_\beta>0 .
\]
Call the maximizing component $X^1$, making this choice once for each $j$.

For $z=(t,x)$ let $E_j(z)$ be the event
$\{\mathcal A_j,\ u<t<b,\ \dist(X^1_t,x)<r/2\}$ and put
$m_j(z)=r^{-d}\PP(E_j(z))$. It vanishes outside $O_j$ for large
$j$ and is bounded by $C_dL$ a.e. By H\"older's inequality,
compression and \eqref{e:tail},
\[
 r^{-d}\E[\mathbf1_{E_j(z)} R_r(t,X^1_t)]
 \le m_j(z)^{1-1/p}L^{1/p}\|R_r(t,x+r\,\cdot)\|_{L^p(B_{1/2})}
 \le C_L m_j(z)^{1-1/p}g_r(z).
\]
The left side integrates to at least $|B_{1/2}|c_\beta$ by Fubini.
Since $\int g_r$ is bounded,
we can choose $z_j=(t_j,x_j)$ with $m_j(z_j)$ bounded above and
away from zero.

Let $c$ be the integral curve of $\bsb_r$ on $[0,1]$ through
$z_j$. For each tuple in the event selected at $z_j$, the first
path stays within distance $r$ of $c$ on $[u,b]$. Indeed, as long
as the distance is at most $2r$, the absolute value of the derivative
of $\dist(X^1_t,c(t))/r$ is bounded by $CH_j^1(t)$, as in
\eqref{e:compare}. For $\eta$ small enough the claim follows by
integrating in both time directions from $t_j$. Thus the second
path stays within distance $2r$ of the center. Moreover,
$w_j(t,c(t))\le CH_j^1(t)$ by \eqref{e:second} and the comparability
of $G_j$ at nearby points.

\step{The limiting field}
Change time along $c$ by
\begin{equation}\label{e:clock}
 s(t_j)=0,\qquad \frac{\dd s}{\dd t}=w_j(t,c(t)).
\end{equation}
The derivative is integrable and at least one, so the inverse
is Lipschitz and both changes of time preserve null sets.
On $[u,b]$ we have
$\int_u^b w_j(t,c(t))\dd t\le C\eta$, so $s_0=s(u)$ and
$s_1=s(b)$ lie in $(-1/2,1/2)$ for small enough $\eta$,
independently of $\beta$. Moreover \eqref{e:drift} gives
\[
       \left|\frac{\dd}{\dd s}(t,c(t))\right|\le C/\kappa_j .
\]
Since $z_j$ approaches $K_0\Subset(0,1)\times\T^d$, the range
of $s$ contains $[-1,1]$ for all large $j$. In the coordinates
$y=(x-c(t))/r$ the vector field for $|s|\le1$ is
\begin{equation}\label{e:v}
 v_j(s,y)=\frac{\dd t}{\dd s}
 \frac{\bsb(t,c(t)+ry)-\bsb_r(t,c(t))}{r}
 =\frac{\dd t}{\dd s}\big(A_j(t,c(t))y+G_j(t,c(t))u_{j,(t,c(t))}(y)\big).
\end{equation}
Here we use the periodic extension in space. Since
$(\dd t/\dd s)w_j=1$, \eqref{e:growth}--\eqref{eq:scaled-B} give
uniform $BV^\B$ bounds on each ball. By Lemma~\ref{l:profile} we
may assume, up to a subsequence, that $v_j\to v$ weakly-$*$ in
$L^\infty_s L^p(B_R)$ for every $R$ and that $z_j\to z_*\in K_0$.
By the bound on the motion of the center,
$(t,c(t))\to z_*$ uniformly for $|s|\le1$. Since
\[
 \B(D_y)v_j(s)=\frac{\dd t}{\dd s}G_j(t,c(t))
                 \theta(t,c(t)+r\,\cdot)\sigma_{j,(t,c(t))},
\]
\eqref{e:outside} and continuity of the polar on $K_0$ yield
\eqref{eq:rank-limit} with $w=\theta(z_*)$. Indeed, the error
made in replacing $\theta$ by $w$ is $o(1)$ in total variation
on each ball, uniformly for a.e.\ $s$, and nonnegativity is
preserved under distributional convergence.

Finally \eqref{e:v} and \eqref{e:fixed-h} give for each fixed $n$
\[
        \limsup_j\esssup_{|s|\le1}\|D_n v_j(s)\|_{L^1(B_6)}\le C_m .
\]
Otherwise, since the affine part has bounded gradient, we could
choose a sequence of time slices contradicting \eqref{e:fixed-h}.
We test $D_n v_j$ against products of $L^1$ functions of time and
continuous matrix fields compactly supported in $B_6$. Transferring
the convolution to the test function allows us to pass the bound
to $v$. Using a countable dense subset of the unit ball of
$C_0(B_6;\R^{d\times d})$, we obtain the estimate for all integers
$n$ on a common set of full measure in time. At each such time
we let $n\to\infty$ and use lower semicontinuity of the variation.

\step{The limiting arcs}
We restrict the probability to the event selected at $z_j$ and
multiply it by $r^{-d}$. The resulting measures $\pi_j$ have mass
bounded above and away from zero. In the moving coordinates the
active marginals on $B_4$ are bounded by $L\dd y$, since the spatial
Jacobian cancels the factor $r^{-d}$. For a path defined on $I$
let $I'=s(\operatorname{int}I)\cap(-1,1)$. Restricting to times
in $I'$ and using the local lift about $c(t)$, we obtain
\begin{equation}\label{e:speed}
 \int\!\int_{\{s\in I':\,y(s)\in B_4\}}
       |\dot y(s)|^p\dd s\dd\pi_j
 \le L\int_{-1}^1\!\int_{B_4}|v_j|^p\dd y\dd s\le C_L .
\end{equation}
Restrict to tuples for which each inner integral is at most $M$,
with $M$ fixed so large that the remaining mass stays bounded
away from zero. Choose $0<\delta<1/4$ with
$M^{1/p}\delta^{1-1/p}<1/8$. On any subarc in $B_4$ of duration
at most $\delta$ the displacement is then less than $1/8$.

Recall that the first two paths stay in $\overline B_2$ on
$[s_0,s_1]$. By \eqref{e:rise} and H\"older's inequality,
$\beta-\delta_j\le 2M^{1/p}(s_1-s_0)^{1-1/p}$.
In case (i), or in case (ii) if $s(\tau)\le s_0-\delta$,
keep these two paths on $[s_0-\delta,s_1]$. They stay in $B_3$
by the displacement bound applied backwards from $s_0$.
Otherwise we keep all three paths on $[s(\tau),s_1]$. The first
two again stay in $B_3$. The third starts at the same point and
hence stays within distance $1/4$ of the first up to $s_0$.
By \eqref{e:compare} its distance from the first remains at most
one up to $s_1$. In applying the displacement bound we may argue
up to the first exit from $B_4$, which the bound itself excludes.

Passing to a subsequence, we may retain one of these alternatives
on sets of mass bounded away from zero. Denote the left endpoint
by $\ell$. We record $\ell,s_0,s_1$ and extend the paths by
constants outside $[\ell,s_1]$. By the uniform $W^{1,p}$ bound
the measures are supported on a common compact set for the topology
of uniform convergence of paths and convergence of marks. We may
therefore pass to a narrow limit. The weak-$*$ convergence of the
fields implies weak $L^1$ convergence on each bounded cylinder.
Lemma~\ref{l:limit} applied to each component therefore gives
integral curves of $v$ with bounded active compression.

In the first alternative the limit paths meet at $s_0$ and reach
distance at least $\beta$ on $[s_0,s_1]$ by \eqref{e:rise}, so that
$\ell<s_0<s_1$. In the second they start together and each pair
reaches distance at least $\beta$ on $[\ell,s_1]$. Indeed maxima
on marked intervals are continuous under this convergence.
These are precisely (a) and (b).
\end{proof}

\subsection{Reduction to one space variable}
We first exclude both alternatives of Proposition~\ref{p:reduction}
when $\B(D)=D$. In this case \eqref{eq:rank-limit} reads
$D_yv=w\sigma$. Equality of mixed derivatives gives
\[
                  w_{ij}\partial_k\sigma=w_{ik}\partial_j\sigma .
\]
If two rows are independent, all spatial derivatives of $\sigma$
vanish. The field is then affine in space with bounded coefficients
on almost every slice. Uniqueness for this linear equation excludes
both alternatives.

Otherwise $w=a\otimes n$ for unit vectors $a,n$. Transverse
derivatives vanish, and the projection of $v$ onto $a^\perp$
is spatially constant. Thus on $B_5$ for almost every $s$,
\[
          v(s,y)=c(s)+a f(s,n\cdot y),
           \qquad c(s)\perp a,\qquad f(s,\cdot)\ \text{nondecreasing}.
\]
Monotonicity follows from $\sigma\ge0$. Averaging over transverse
unit balls and taking one-sided limits of the monotone functions
gives measurable representatives. By compression these identities
hold along almost every path for a.e.\ time at which it is active.
We restrict to such paths. Since the curves in each pair or triple
meet, their differences are parallel to $a$. The normal coordinates
$z=n\cdot y$ have bounded active compression, since the sections
of $B_4$ have uniformly bounded area, and satisfy
\[
                   \dot z=n\cdot c(s)+(n\cdot a)f(s,z).
\]
If $n\cdot a\le0$, normal distances cannot increase. After a meeting
the normal coordinates agree, so the two curves have the same
derivative almost everywhere and coincide. If $n\cdot a>0$, two
paths in a tuple can differ only in their component along the
fixed direction, and hence have distinct normal coordinates
whenever they differ. For any two scalar solutions,
strict order at one time persists at all later common times, since
a positive difference cannot decrease while positive.

In case (a) we can choose a set of pairs of positive mass and
fixed rational times $q<t$ in the interior of their intervals
such that the two curves meet between $q$ and $t$ and their normal
coordinates lie on opposite sides of a fixed rational number at
$t$. By preservation of strict order, the two normal coordinates
at $q$ must coincide. Moreover, this common value is the same for
all these pairs, since different values would give disjoint
intervals between the two positions at $t$. This contradicts
compression at $q$.

In case (b), once two paths differ they remain distinct. On a set
of positive mass we may therefore choose a common rational interior
time $t$ and two fixed rationals separating the three normal
positions at $t$. We can fix a triple such that the triples
starting no later than its initial time $\alpha$ have positive mass.
This is possible since, in two independent draws, the first triple
starts no later than the second with probability at least $1/2$.
At $\alpha$ the middle path of each of these triples, ordered
according to the normal positions at $t$, must have the same normal
position as the fixed triple. Otherwise preservation of strict
order would place it outside the interval between the two extreme
positions of the fixed triple at $t$. This would contradict the
choice of the two separating rationals. The resulting concentration
is impossible, since the marginal of the middle paths at $\alpha$
is bounded by the sum of the three coordinate marginals, all
atomless by \eqref{eq:active} and the observation following it.

\subsection{Conclusion of the separation argument}
It follows that for fields with integrable spatial $BV$ norm
neither (i) nor (ii) is possible. Indeed, for the full gradient
$\Sigma(w)$ has at most one element, so either family would give
(a) or (b) for a field just considered.

The same $BV$ conclusion excludes (a) and (b) for \emph{any}
field with the bounds of Proposition~\ref{p:reduction}. To see
this, cut off the field outside $B_5$, periodize on a larger cube
and rescale. In (a) restrict to a common closed interval with
rational ends containing a meeting in its interior and with
distinct final positions, on a set of positive mass. Mark the last
meeting on that interval to obtain (i). In (b) if some pair meets
in the interior and differs at a later time on a set of positive
mass, the same argument applies. Otherwise for each pair choose an interior time
at which it differs. It must be distinct at every earlier interior
time. Thus there is an initial interval of positive length on
which all three are pairwise distinct after the common start.
Truncate at a rational time in this interval, fixed on a set of
positive mass, to obtain (ii) after rescaling the time cylinder.
Restriction, normalization and linear changes of time and space
preserve bounded active compression. All choices of intervals
are countable, and the last meeting times are Borel.

\begin{proof}[Proof of Theorem~\ref{t:main}]
The measure bound was proved in Subsection~\ref{subsec:meet}.
If $\lambda_1$ charged the set where $\#\Sigma(\theta)<\infty$,
the pairs with distinct final positions would give (i), with
$\tau$ their last meeting. Proposition~\ref{p:reduction} and
the preceding argument give a contradiction.
\end{proof}

\section{Non-branching and arcs with a common endpoint}\label{s:triple}

\subsection{Localization and measures on arcs}
We return to complex elliptic operators in dimension $d\ge1$.
We first extend the no-splitting result to open sets. We then
consider integral curves defined on intervals which may vary
from one curve to another.

\begin{corollary}[No splitting in open sets]\label{cor:local-nosplit}
Let $J\subset[0,T]$ be a closed interval and assume
\eqref{eq:strain-hyp} on $J$ for every compact $K\subset\Omega$.
Then Corollary~\ref{thm:tube-nosplit} holds for pairs of integral
curves in $\Omega$ on $J$, with any prescribed $s\in J$.
\end{corollary}

\begin{proof}
Restrict the measure to pairs whose images lie in a fixed
compact $K\subset\Omega$, without renormalizing. Choose
$\chi\in C_c^\infty(\Omega)$ equal to one near $K$.
The paths solve the equation for $\chi\bsb$,
and, on extending by zero,
\[
\B(D_x)(\chi \bsb_t)=\chi\B(D_x)\bsb_t+B(\bsb_t\otimes\nabla\chi)\dd x.
\]
We periodize the extended field in a cube of side $L$ containing
$\supp\chi$ in its interior. Rescaling to the unit torus multiplies
the compression bound by $L^d$. We can therefore apply
Corollary~\ref{thm:tube-nosplit}, since the projection is injective
on $K$. An exhaustion of $\Omega$ by compact sets concludes the proof,
as every path has compact image.
\end{proof}

We recall the notion of Lagrangian representation used in
\cite[Definition~6.1 and Proposition~6.3]{AmbrosioBianchiniRenziVitillaro},
based on the decomposition of currents in \cite{AmbrosioRenziVitillaro}.

\begin{definition}[Lagrangian representation]\label{def:representation}
Let $q\ge0$ be bounded and compactly supported in $\R^{1+d}$,
with $\bsb\in L^1_{\rm loc}(\R^{1+d};\R^d)$ and $\nu=\Db q$
a finite measure. An integral arc is an integral curve $\gamma$
on a nondegenerate compact interval $[\ell_\gamma,r_\gamma]$.
Denote its initial and final space-time points by
$z_\ell(\gamma)=(\ell_\gamma,\gamma(\ell_\gamma))$ and
$z_r(\gamma)=(r_\gamma,\gamma(r_\gamma))$, respectively.
We identify each arc with the pair of its endpoint times and
the continuous path obtained by extending it constantly outside
its interval. We use the corresponding Borel structure, with the
topology of locally uniform convergence on paths. The condition
that an arc be integral is Borel. Indeed, once the speed is
integrable, it suffices to check the integral equation between
rational times in the interior of the interval.

A Lagrangian representation of $q(1,\bsb)$ is a finite positive measure
$\eta$ on integral arcs such that
\[
\int\!\int_{\ell_\gamma}^{r_\gamma}
\varphi(t,\gamma(t)) \dd t \dd \eta(\gamma)
=\int_{\R^{1+d}}\varphi q \dd t \dd x,\qquad
(z_\ell)_\#\eta=\nu^+,\qquad (z_r)_\#\eta=\nu^-
\]
for all nonnegative Borel functions $\varphi$.
\end{definition}

The existence of such a representation follows from the result
cited above. If necessary, we first cut off the field outside a
neighborhood of the support of $q$. By the occupation identity and
continuity, almost every arc lies entirely in this support and is
therefore an integral arc of the original field. Disintegration
with respect to time gives, for a.e.\ $t$,
\[
(\ev_t)_\#\big(\mathbf1_{\{\ell_\gamma<t<r_\gamma\}}\eta\big)
=q_t \dd x .
\]

\begin{proposition}[Simultaneous non-branching]\label{prop:simultaneous}
Let the assumptions on $\bsb$ in Corollary~\ref{thm:tube-nosplit}
or Corollary~\ref{cor:local-nosplit} hold on a compact time
interval $J$. Let $P$ be a nonnegative measure on integral
curves on $J$, with bounded compression. There is a Borel set
of full $P$-measure such that two curves in this set which
meet at \emph{any} time of $J$ coincide on $J$.

In the case of a finite measure on integral arcs, assume that
the marginal of the arcs active at $t$ is bounded by $K\dd x$
for a.e.\ $t$ and that the local hypotheses on the field hold
on every compact subinterval of the open time interval under
consideration. Then there is a set of full measure such that any
two arcs in this set meeting in the interior of both intervals
coincide on their overlap.
\end{proposition}

Compare \cite[Theorem~4.3 and Corollary~4.5]{AmbrosioBianchiniRenziVitillaro}
for generalized regular Lagrangian flows, and
\cite{BianchiniBonicatto} for representations by arcs.

\begin{proof}
Write $J=[a,b]$. By compression at $a$, $P$ is $\sigma$-finite.
If $P\ne0$, we can replace it by an equivalent probability whose
density with respect to $P$ is bounded. This preserves bounded
compression. Let
$F$ be the Borel set of distinct pairs meeting at some time in $J$.
We claim that every coupling of $P$ with itself gives zero mass
to $F$. Indeed, restrict the coupling to $F$ and follow the first
path up to the first meeting time and the second path thereafter.
This time is Borel, as one sees by taking the minimum of the
distance between the paths on $[a,t]$. At each time the marginal
of the resulting path is bounded by the sum of the two original
marginals. The new path agrees with the first at $a$ and with the
second at $b$. By the no-splitting property it coincides with both
on the whole interval, proving the claim.

By Kellerer's duality
\cite[Theorem~2.12]{AmbrosioBianchiniRenziVitillaro}, there are
Borel $P$-null sets $A,B$ such that every pair in $F$ has its
first member in $A$ or its second member in $B$. It suffices to
remove $A\cup B$.

For the assertion about arcs, retain those whose interiors contain a given
closed interval with rational endpoints and restrict them to that
interval. The marginal bound holds there at every time by weak
continuity. Apply the first assertion and discard the exceptional
sets for this countable collection of intervals. Any interior
meeting and any other interior time in the overlap can be included
in one such interval. Continuity gives equality up to the ends
of the overlap.
\end{proof}

\subsection{The number of continuations}
The preceding proposition leaves open what happens when two
arcs meet at their common initial point. They may separate
immediately. Indeed, for $\bsb(x)=\sgn x$ on the line, choose
the initial time $\tau$ uniformly in $[0,1]$ and consider
$x=\pm(t-\tau)$ for $\tau<t<1$. Both families have bounded
active compression. The following theorem shows why the same
construction cannot give three distinct continuations.

\begin{theorem}[Arcs with a common initial or final point]\label{thm:triple}
Fix a closed interval $J\subset[0,T]$ and assume the hypotheses
of Corollary~\ref{cor:local-nosplit} on $J$. Let $\Pi$ be a finite
measure on triples of integral arcs $X^i:[\tau,\omega_i]\to\Omega$
starting together, with $[\tau,\omega_i]\subset J$. The common
initial point and the three intervals may depend on the triple.
Assume that each component has bounded active compression, i.e.,
that for some $L<\infty$,
\[
 (X^i_t)_\#(\mathbf1_{\{\tau<t<\omega_i\}}\Pi)
                 \le L\dd x\qquad (i=1,2,3)\quad\text{for a.e. }t .
\]
Then for almost every triple two arcs agree on their common interval.
The same holds with final points in place of initial points.
\end{theorem}

\begin{proof}
Suppose that on a set of positive measure no two arcs agree on
their overlap. Applying Proposition~\ref{prop:simultaneous} to the
sum of the three component laws, we may assume that the three
positions are distinct throughout the common interior. By
countability we can fix a rational time in this interior for a
set of triples of positive measure. We restrict to this set,
truncate the arcs at that time and normalize the measure.
For $d\ge2$ the localization of
Corollary~\ref{cor:local-nosplit} gives a family of type (ii)
in Subsection~\ref{s:local}. By Lemma~\ref{t:complex} and
Proposition~\ref{p:reduction} this is impossible, as shown in
Section~\ref{s:assemble}. In dimension one append the same
independent uniform spatial coordinate to all three arcs, as
in Corollary~\ref{thm:tube-nosplit}. Time reversal gives the
assertion at final points.
\end{proof}

\section{Chain rules and representation of measure sources}\label{sec:atlas}

\subsection{The positive and negative parts of a density}\label{sec:tube-local}
In order to apply the representation by arcs to a signed density,
we first show that its positive and negative parts have measure
sources whenever the density itself does. We use \eqref{eq:log-cost}
and the logarithmic transport distances of Seis~\cite{Seis}.
For the construction with an isolated point, the properties of
optimal potentials and the differentiation of the cost, we refer to
\cite[Corollaries~9--10 and Lemmas~14 and~17 in the preprint]{CJMO2019}.
For earlier estimates in $BD$ see
\cite[Lemma~4.1]{AmbrosioCrippaManiglia} and
\cite[proof of Proposition~5.10, Step~1]{BianchiniBonicatto}.

\begin{lemma}\label{l:parts}
Assume \eqref{e:real}, $\bsb\in\BVBloc$ and
$q\in L^\infty_{\rm loc}(Q)$ with $\nu=\Db q\in\mathcal M_{\rm loc}(Q)$.
Then $\Db q^\pm$ are locally finite measures. More precisely, on
every open cylinder $U\Subset Q$,
\begin{equation}\label{e:abs}
        \big|\Db |q|\big|\le|\nu|+C_{\B}\|q\|_{L^\infty(U)}|\mu^s|,
                     \qquad \mu=\B(D_x)\bsb .
\end{equation}
\end{lemma}

\begin{proof}
Fix $0\le\psi\in C_c^\infty(U)$. Replace $q,\bsb$ by $\chi q,\zeta\bsb$
with smooth cutoffs in $U$ taking values in $[0,1]$, $\chi=1$ near
$\supp\psi$ and $\zeta=1$ near $\supp\chi$. The new source is
$\chi\nu+q\partial_{\bsb}\chi\,\dd t\dd x$. Extend by zero,
periodize in a cube of side $R$ and rescale space and time by
the same factor $1/R$. This preserves the values of the field
and scales both source and variation by $R^{-d}$. Write
$M=\|q\|_{L^\infty(U)}$ for the original bound.
In dimension one adjoin a periodic variable and use the full
gradient of $(\bsb,0)$, controlled by $|\mu|$ by ellipticity.

For $f\in L^1(\T^d)$ put
\[
 N_\delta(f)=\max\left\{\int\phi f\dd x:\ |\phi|\le1,\quad
     |\phi(x)-\phi(y)|\le c_\delta(\dist(x,y))\right\}.
\]
As $\delta\downarrow0$ this quantity tends to $\|f\|_1$.
Indeed, by concavity of the cost, any test function bounded by
one with Lipschitz constant $L>0$ becomes admissible upon
multiplication by $c_\delta(r)/2\to1$, where $r=\min(D_*,2/L)$.
Write $\psi_t=\psi(t,\cdot)$. For $|f|\le M\psi_t$, every
maximizer satisfies
\begin{equation}\label{e:dual-bound}
       \left|\int f\bsb_t\cdot\nabla\phi\dd x\right|\le M\int\psi(t,x)a_\delta(t,x)\dd x.
\end{equation}
To prove this estimate, equip the torus with the metric
$c_\delta\circ\dist$. Since its diameter is two, we may adjoin a
point at distance one from every point of the torus. We give
$f^+\dd x,f^-\dd x$ the same mass by adding the missing mass at
this point. By Kantorovich--Rubinstein duality, with $\phi=0$
at the added point, an optimal plan pairs points of the torus
only where $\phi(x)-\phi(y)=c_\delta(\dist(x,y))$. Translating
both points by the same vector gives $\nabla\phi(x)=\nabla\phi(y)$,
and varying just one point bounds the common norm by
$c_\delta'(\dist(x,y))$. At points paired with the added point
we have $|\phi|=1$, so the gradient vanishes. These assertions
hold almost everywhere with respect to the plan, since both
marginals are absolutely continuous on the torus. Their sum there
is $|f|\dd x$, and \eqref{eq:log-cost} gives \eqref{e:dual-bound}.

Mollify in space-time to obtain
\[
 \partial_t q_n+\diver_x(\bsb q_n+R_n)=\nu_n,\qquad
 R_n=(\bsb q)_n-\bsb q_n\longrightarrow0\quad\text{in }L^1 .
\]
The function $t\mapsto N_\delta(\psi_t q_n(t,\cdot))$ is Lipschitz.
At a time of differentiability, fix any maximizer $\phi$ at that
time. The integral against this fixed test function has the same
derivative, since it lies below the maximum and agrees with it at
the time under consideration. Thus
\[
 \frac{\dd}{\dd t} N_\delta(\psi_t q_n(t,\cdot))
 =\int\left(\phi q_n\partial_{\bsb}\psi+\phi\psi\nu_n
      +\psi q_n\bsb\cdot\nabla\phi+R_n\cdot\nabla(\phi\psi)\right)\dd x .
\]
Here we integrate by parts with the smooth flux $(\bsb q)_n$
before splitting it into $\bsb q_n+R_n$.
In the first term replacing $\phi q_n$ by $|q_n|$ costs at most
\[
 A\left(\|\psi_t q_n\|_1-N_\delta(\psi_t q_n)\right)
       +2M\int (|\partial_{\bsb}\psi|-A\psi)_+\dd x
\]
for any $A>0$, by $|q_n|-\phi q_n\ge0$. Bound the other terms
by $\int\psi|\nu_n|\dd x$, \eqref{e:dual-bound} and
$C_{\psi,\delta}\|R_n(t,\cdot)\|_1$, respectively. The bounds
are independent of the choice of maximizer. Upon integration in
time the derivative gives zero by the compact support of the test
function. Positivity of the mollifier gives
$\limsup_n\int\psi|\nu_n|\dd t\dd x\le\int\psi\dd|\nu|$.
We let first $n\to\infty$ and then $\delta\downarrow0$, using
\eqref{eq:log-singular} and dominated convergence for the
difference of the two norms. Finally we let $A\to\infty$,
observing that $\partial_{\bsb}\psi=0$ wherever $\psi=0$.
We obtain
\[
 \left|\int |q|\partial_{\bsb}\psi\dd t\dd x\right|
   \le\int\psi\dd|\nu|+C_{\B}M\int\psi\dd|\mu^s|,
\]
which proves \eqref{e:abs} and hence the lemma.
\end{proof}

\subsection{A criterion for the signed chain rule}\label{s:median}
Here we assume only real ellipticity. We characterize the two
properties of arcs proved in Section~\ref{s:triple} by a
conservation law for a single nonlinear function of the solution.

\begin{proposition}\label{prop:criterion}
Assume \eqref{e:real} and $\bsb\in\BVBloc$. Fix $k\ge2$ and
a nonlinear continuous function $H_0:\R^k\to\R$ satisfying
\eqref{eq:odd}. One may take $H_0(x,y)=\operatorname{med}(0,x,y)$
for $k=2$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*,itemsep=2pt]
\item For every finite law on tuples of integral arcs in $Q$
with bounded active compression, the following two properties
hold almost surely. Two arcs meeting in the interior of both
intervals agree on their overlap. Among three arcs with a common
initial or a common final point, two agree on their overlap.
\item The conclusions of Theorem~\ref{thm:odd} hold for every
input dimension on every $I\times\Omega$, with $I\subseteq(0,T)$
an open interval.
\item On each such cylinder, if $\Db w=0$ and $w$ is bounded
with values in $\R^k$ and support in $I\times K$ for some compact
$K\subset\Omega$, then $\int_\Omega H_0(w_t)\dd x$ is constant
for almost every $t\in I$.
\end{enumerate}
\end{proposition}

\begin{proof}
\step{Comparison for the median}
Assume \textup{(i)} and fix one of the cylinders in the statement,
still denoted by $Q$. Let $f_1,f_2,f_3$ be locally bounded real
densities with locally finite sources and let $m$ be their
pointwise median. By Lemma~\ref{l:parts} this class is closed
under maxima and minima, hence also under medians. We claim that
for any locally finite signed measure $\sigma$,
\[
     \Db f_i\le\sigma\quad(i=1,2,3)\qquad\Longrightarrow\qquad
     \Db m\le\sigma .
\]
Suppose the conclusion fails. Restrict $(\Db m-\sigma)^+$ to
a compact set of positive mass in $Q$, obtaining $\lambda$.
Choose $0\le\chi\in C_c^\infty(Q)$ equal to one near this set.
For $h_i=\chi(m-f_i)$ we have
\[
  \lambda\le(\Db h_i)^+
      \le(\Db h_i^+)^++(\Db h_i^-)^- .
\]
We represent $h_i^\pm$ as in Definition~\ref{def:representation},
cutting off $\bsb$ outside a neighborhood of $\supp\chi$.
For each index we mark the initial point of every positive arc
and the final point of every negative arc. The measure on the
right is precisely the distribution of these marked points.
We disintegrate the sum of the two laws with respect to the
marked point, retaining the sign of each arc. Given the marked
point, we take the product of the three conditional laws and
integrate it against $\lambda$. Each marginal is dominated by
the corresponding sum of laws and hence has bounded active
compression. All arcs lie in $\supp\chi$. By the occupation
identity, $m>f_i$ a.e.\ along a positive arc and $m<f_i$ a.e.\
along a negative one.

Consider separately the possible choices of signs. If all three
signs agree, two arcs coincide near the marked point by
\textup{(i)}. Otherwise we concatenate the arc of opposite sign
with each of the two arcs of like sign, in time order. The
resulting pair has bounded active compression by
\eqref{eq:active}. The marked point is now interior to both arcs,
so \textup{(i)} again gives agreement of the two arcs of like sign
near that point. In either case two entries are strictly below the
median or two are strictly above it, a contradiction. Applying the
same argument to the negatives gives comparison from below.

\step{Interpolation}
To prove \textup{(ii)} take $w,\nu=\Db w,H$ as in
Theorem~\ref{thm:odd}. First take $H$ scalar and put $L=\Lip(H)$.
On any finite set of unit vectors $x_i$ we can interpolate $H$
by taking successive medians of linear forms of norm at most $L$. Indeed, for two
points $x,y$ a single form suffices by Hahn--Banach, since
\[
       |aH(x)+bH(y)|=|H(ax)-H(-by)|\le L|ax+by| \qquad (a,b\in\R).
\]
For three or more points, omit each of the first three points
in turn and take the median of the three interpolants obtained
by induction. At each point at least two of the interpolants
take the prescribed value.

The resulting function $F$ satisfies \eqref{eq:odd} and is
$L$-Lipschitz, since the median is $1$-Lipschitz in the maximum
norm. Comparison at each step gives $|\Db F(w)|\le L|\nu|$.
Using a finite $\delta$-net of the unit sphere gives
$|F(z)-H(z)|\le2L\delta|z|$ for all $z$. Let $\delta\downarrow0$
in distributions. For vector targets first apply the estimate
to the coordinates, then test the resulting density relative to
$|\nu|$ against a countable dense set of unit linear functionals.
This proves \eqref{eq:odd-bound}. The estimate still holds if $w$
takes values in a cone closed under real scalars and $H$ is defined
only there. Simply take the net in its intersection with the sphere.

Suppose now that $\nu=0$ and put $m=|w|$. Given $\psi\in C_c^1(Q)$,
push forward $m\partial_{\bsb}\psi\,\dd t\dd x$ on $\{m>0\}$ by
$w/m$. The resulting finite signed measure on the unit sphere
annihilates every smooth odd function $f$. Indeed, apply the
preceding estimate to the Lipschitz map $z\mapsto |z|f(z/|z|)$,
set equal to zero at the origin. By density the measure is invariant
under reflection through the origin and therefore annihilates every
integrable odd Borel function. Apply this to each component of
$H$ on the sphere, using $|H(w)|(1+|\bsb|)\in L^1_{\rm loc}(Q)$.

\step{Recovering the properties of arcs}
Since $|H_0(z)|\le C|z|$ by homogeneity and continuity,
\textup{(ii)} implies \textup{(iii)} by testing with a spatial
cutoff equal to one near $K$. Assume \textup{(iii)} and choose
$a,b\in\R^k$ with $H_0(a+b)\ne H_0(a)+H_0(b)$.

Suppose that the pairs which meet in the interior of both intervals
and subsequently separate form a set of positive measure. On a
subset of positive measure we can fix a common interval
$[\ell,r]$ in the two interiors and a closed interval
$J\subset(\ell,r)$ containing a meeting time of each pair.
We can also require that the paths stay in a fixed compact
subset of $\Omega$ and that their positions lie in two fixed
disjoint balls on a common interval just before $r$. Indeed,
it suffices to consider countably many choices, using rational
times, a compact exhaustion and a countable basis of balls.
We normalize the restricted measure and follow the first path
up to the first meeting in $J$, then the second path. The first
path and the resulting path agree near $\ell$ and lie in disjoint
balls near $r$.

Their marginal densities $q_1,q_2$ are bounded by compression
and solve the homogeneous equation on $(\ell,r)$ by integration
along the paths. For $w=aq_1+bq_2$ the spatial integral of
$H_0(w)$ equals $H_0(a+b)$ near $\ell$ and $H_0(a)+H_0(b)$ near
$r$, a contradiction. Time reversal excludes separation in the
other direction.

Now suppose that on a set of triples of positive measure the
three arcs start together but no two agree on their overlap.
By the result for pairs, the three positions are distinct
throughout the common interior. Restrict
as above and normalize so that all paths start after a fixed
$\ell>0$, extend beyond a fixed $r$ and lie in three disjoint balls
on a common interval just before $r$. We may leave a fixed gap
after $\ell$ before any path starts. The three active marginal
densities $q_i$ on $(\ell,r)$ have the same source, the law of the
common initial point. Hence
\[
                        w=aq_1+bq_2-(a+b)q_3
\]
has zero source. The spatial integral of $H_0(w)$ is zero near
$\ell$ and $H_0(a)+H_0(b)-H_0(a+b)$ near $r$, again impossible.
Time reversal treats final points.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:odd}]
For complex elliptic $\B$, condition \textup{(i)} follows from
Proposition~\ref{prop:simultaneous} and Theorem~\ref{thm:triple},
by exhausting $(0,T)$ by compact intervals. Apply
Proposition~\ref{prop:criterion}.
\end{proof}

\step{A counterexample for a real elliptic operator}
On $(0,2)\times\R^2$ take
\[
 \B(D)v=(\diver v,\partial_1v_2-\partial_2v_1),\qquad
 \bsb(x)=\frac{x}{2\pi |x|^2}\quad(x\ne0),\qquad \bsb(0)=0.
\]
The symbol has determinant $\xi_1^2+\xi_2^2$, so $\B$ is real elliptic
but not complex elliptic. Since $\bsb=(2\pi)^{-1}\nabla\log|x|$,
we have $\B(D)\bsb=(\delta_0,0)$ and $\Sigma(e_1)=\R\mathbf P^1$.

For $0<\tau<1$ and $\omega_\theta=(\cos\theta,\sin\theta)$ the arcs
\[
 X_{\tau,\theta}(t)=\sqrt{(t-\tau)/\pi}\,\omega_\theta,
                  \qquad \tau\le t\le1,
\]
are integral curves of $\bsb$, with speed integrable at $\tau$.
For $0<t<1$ the active marginal of $\dd\tau\,\dd\theta/(2\pi)$,
$0\le\theta<2\pi$, is volume on $B_{\sqrt{t/\pi}}$, since
$\tau=t-\pi r^2$ and $|\dd\tau|=2\pi r\dd r$. Taking the three angles $\theta,\theta+2\pi/3,
\theta+4\pi/3$ gives three distinct arcs with the same initial
point and bounded active compression. Thus condition \textup{(i)}
of Proposition~\ref{prop:criterion} fails.

For a bounded measurable function $f$ on the circle, scalar or
vector valued, set $q_f(t,r\omega_\theta)=\mathbf1_{\{\pi r^2<t\}}f(\theta)$
for $r>0$, $0<t<1$, and $q_f(t,0)=0$.
Integrating $\partial_{\bsb}\varphi$ along each arc gives
$-\varphi(\tau,0)$ for $\varphi\in C_c^1((0,1)\times\R^2)$.
Weighting by $f(\theta)$ and integrating in $\tau,\theta$ gives
\[
 \Db q_f=\left(\frac1{2\pi}\int_0^{2\pi}f(\theta)\dd\theta\right)
             \dd t\otimes\delta_0 .
\]
Take $f$ equal to $e_1,e_2,-e_1-e_2$ on successive thirds of the
circle. Then $w=q_f$ satisfies $\Db w=0$,
whereas for the Lipschitz map $H(z)=\operatorname{med}(0,z_1,z_2)$,
which satisfies \eqref{eq:odd}, we obtain
\[
 \Db H(w)=-\tfrac13\dd t\otimes\delta_0,\qquad
 \Db|w_1|=\tfrac23\dd t\otimes\delta_0 .
\]
In particular $\int_{\R^2}H(w_t)\dd x=-t/3$. Thus \eqref{eq:odd-bound}
fails and the singular term in \eqref{e:abs} cannot be dropped.

The same example shows why the direction hypothesis enters
\eqref{e:two}. Cut off the field near the boundary of a fundamental
square centered at zero and periodize it. Take a radial mollifier
and $K_0=[1/4,3/4]\times\{0\}$. On $r_{j+h}<|x|<r_j$ for large $j$,
harmonicity gives $A_{j+h}=D\bsb$, of norm $\sqrt2/(2\pi|x|^2)$,
while $|A_j|\le C r_j^{-2}$ by scaling. Hence
$\int_{B_{r_j}}|A_{j+h}-A_j|\dd x\ge\sqrt2\,h\log 2-C$,
so \eqref{e:two} fails without the finiteness assumption, since
$[1/4,3/4]\times B_{r_j}\subset O_j$ for large $j$.

The radial field in this example also gives a converse to
Theorem~\ref{thm:odd} if we require the chain rule to persist
under small perturbations of the operator. Fix $d\ge2$ and a
nonzero linear functional $\lambda$ on $V$. Let $\mathcal E_\lambda$
be the class of linear maps $B:\R^{d\times d}\to V$ satisfying
\eqref{e:real} and $\lambda\circ B=\tr$, with the relative
topology induced by the operator norm. Thus the same linear
combination of the components of $\B(D)\bsb$ gives $\diver\bsb$
throughout this class.

\begin{theorem}[Structural stability of the signed chain rule]\label{thm:operator-stability}
Let $\mathcal R\subset\mathcal E_\lambda$ consist of the maps $B$
for which the conclusions of Theorem~\ref{thm:odd} hold on every
cylinder $Q$ for every $\bsb\in\BVBloc$. Then
\[
  \operatorname{int}_{\mathcal E_\lambda}\mathcal R
  =\{B\in\mathcal E_\lambda:\B\text{ is complex elliptic}\}.
\]
The interior is unchanged if one requires only that
\[
 \diver(\bsb u)=\diver(\bsb v)=0
 \quad\Longrightarrow\quad
 \diver\big(\bsb\,\operatorname{med}(0,u,v)\big)=0
\]
for every stationary field $\bsb\in BV^\B_{\rm loc}(\R^d)$ and
all $u,v\in L^\infty(\R^d)$.
\end{theorem}

\begin{proof}
Complex ellipticity is open by compactness of the complex unit
spheres. Theorem~\ref{thm:odd} therefore gives one inclusion.
Since the stationary implication follows by taking time-independent
data, it suffices to approximate every $B\in\mathcal E_\lambda$
which is not complex elliptic by maps in $\mathcal E_\lambda$
for which this implication fails.

Take $a,\xi\in\C^d\setminus\{0\}$ with $B(a\otimes\xi)=0$.
Write $\xi=p+\I q$ with $p,q$ real. For real $\eta\ne0$,
$\B(\eta)$ is injective even on $\C^d$, by taking real and
imaginary parts. Thus $p,q$ are linearly independent.
Since $\lambda\circ B=\tr$, we have
$p\cdot a+\I q\cdot a=0$, using the bilinear product.

Suppose first that $p\cdot a\ne0$. Dividing $a$ by $p\cdot a$
we obtain $p\cdot a=1$ and $q\cdot a=\I$. Adapting the construction
in \cite[proof of Theorem~4.18]{BDG}, we set $z=\xi\cdot x$ and
\[
  \bsb(x)=\frac{1}{2\pi}\operatorname{Re}\frac{a}{z}
      \quad(z\ne0),\qquad \bsb=0\quad(z=0).
\]
Off $\{z=0\}$ we have $\B(D)\bsb=0$ since
$D\bsb=-(2\pi)^{-1}\operatorname{Re}((a\otimes\xi)/z^2)$.
The field is locally integrable. Integration by parts on
$\{|z|>\delta\}$ shows that $\B(D)\bsb$ is a locally finite
measure, since on compact sets the boundary area is $O(\delta)$
and $|\bsb|=O(\delta^{-1})$ there. For a related construction
with a source of codimension two, see \cite{GRVS}.

Complete $(p\cdot x,q\cdot x)$ to linear coordinates $(z,y)$.
The first two components of the transformed field are
$(p\cdot\bsb,q\cdot\bsb)=(\operatorname{Re}z,\operatorname{Im}z)/(2\pi|z|^2)$.
The other components are independent of $y$ and contribute
nothing to the divergence. Hence $\sigma=\diver\bsb$ is a nonzero
positive measure on $\{z=0\}$. For every bounded Borel function
$f$ on the circle, polar integration in $z$ gives
\[
 \diver\big(\bsb f(\arg z)\big)
   =\left(\frac1{2\pi}\int_0^{2\pi}f(\theta)\dd\theta\right)\sigma .
\]
The constant Jacobian of the change of coordinates cancels.
Let $(u,v)$ take the values $(1,0)$, $(0,1)$ and $(-1,-1)$
as $\arg z$ ranges over successive thirds of the circle. Then
\[
 \diver(\bsb u)=\diver(\bsb v)=0,\qquad
 \diver\big(\bsb\,\operatorname{med}(0,u,v)\big)=-\tfrac13\sigma .
\]

It remains to consider $p\cdot a=0$. Choose $h\in\C^d$ with
$p\cdot h=1$, $q\cdot h=\I$ and put
$Z_\varepsilon=(a+\varepsilon h)\otimes\xi$ for real $\varepsilon$.
All these matrices have zero trace. Let $\Pi_\varepsilon$ be the
orthogonal projection onto the real span of
$\operatorname{Re}Z_\varepsilon$ and $\operatorname{Im}Z_\varepsilon$.
These two matrices are independent at $\varepsilon=0$, since
otherwise a complex multiple of $Z_0$ would be a nonzero real
rank one matrix in the kernel of $B$. Hence
$\Pi_\varepsilon\to\Pi_0$. Set
\[
 B_\varepsilon=B\circ(I-\Pi_\varepsilon).
\]
Since $B\Pi_0=0$, we have $B_\varepsilon\to B$. Moreover
$\lambda\circ B_\varepsilon=\tr$, and real ellipticity persists
for small $\varepsilon$. Since $B_\varepsilon(Z_\varepsilon)=0$
and $p\cdot(a+\varepsilon h)=\varepsilon$, the first case applies
for all sufficiently small $\varepsilon\ne0$.
\end{proof}

For the rest of this section $\B$ is complex elliptic and $\bsb\in\BVBloc$.

\step{The range of the source}
For a Lipschitz map $H$ as in Theorem~\ref{thm:odd}, we can refine
\eqref{eq:odd-bound} by specifying the possible values of the
density of the source. Writing $e=\dd\nu/\dd|\nu|$, we claim that
\begin{equation}\label{eq:increments}
 \frac{\dd\Db H(w)}{\dd|\nu|}
       \in\overline{\{H(z+e)-H(z):z\in\R^k\}}
           \qquad |\nu|\text{-a.e.}
\end{equation}
Indeed, whenever a locally bounded vector $W$ with measure source
takes values in a cone $C$ closed under real scalars, the polar
of $\Db W$ belongs to $\overline{C-C}$ almost everywhere for
$|\Db W|$. To see this take a unit vector $u$ outside this closed
set and let $P$ be orthogonal projection onto $u^\perp$. For
$z\in C-C$ we have $|Pz|\ge a|z|$ with $a=\dist(u,C-C)>0$,
by minimizing $|u-tz|$ over $t\in\R$. The map
$Px\mapsto u\cdot x$ on $P(C)$ is thus well defined,
$a^{-1}$-Lipschitz and homogeneous for real scalars. Applying
\eqref{eq:odd-bound} to $PW$ gives
$|u\cdot\Db W|\le a^{-1}|P\Db W|$. Thus, up to a null set,
the polar avoids a neighborhood of $u$. A countable subcover of
the complement of the closed set gives the assertion.

Apply this to $W=(w,H(w))$ and $C=\operatorname{graph}H$.
Since $|\Db W|\ll|\nu|$, the density $\dd\Db W/\dd|\nu|$
still lies in $\overline{C-C}$. In approximating this density
by differences $(v,H(z+v)-H(z))$, replacing $v$ by $e$ costs
at most $(1+\Lip(H))|v-e|$. This proves \eqref{eq:increments}.

\step{Sharpness}
For $a\in\R\setminus\{0\}$ and $z\in\R^k$, take $(\bsb,w)=(1,z)$
on $x<0$ and $(\bsb,w)=(1/a,az)$ on $x>0$, independently of time.
Then $\bsb w=z$ a.e., whereas
\[
     \Db H(w)=\big(a^{-1}H(az)-H(z)\big)\dd t\otimes\delta_0 .
\]
Both the composite and its flux are locally integrable for every
finite-valued Borel $H$. Preservation of solutions thus forces
\eqref{eq:odd}, including $H(0)=0$ by taking $z=0$, $a=2$.
For $\bsb=0$, a jump in time between arbitrary constant states
gives the lower bound $\Lip(H)$ for the constant in \eqref{eq:odd-bound}.
Jumps from $z$ to $z+e$ realize every increment in \eqref{eq:increments},
so the closed set there is optimal for each prescribed unit $e$.

\subsection{A chain rule with two measure sources}
We now express the source of the composite density in terms of
two scalar states. For a formula of this type in the steady planar
case see Bianchini and Gusev
\cite[Theorem~7.1]{BianchiniGusev}. For a derivation along
characteristics see also
\cite[Proposition~6.19 and Corollary~6.20]{AmbrosioBianchiniRenziVitillaro}.

For a locally Lipschitz function $\beta$ on $\R$ put
\[
 \beta[a,b]=\frac{\beta(b)-\beta(a)}{b-a}\quad(a\ne b),\qquad
 \beta[a,a]=\beta'(a),
\]
using any locally bounded Borel representative of the weak derivative.

\begin{proposition}\label{prop:states}
Let $\rho,u\in L^\infty_{\rm loc}(Q)$ be real valued and let
$\kappa=\Db\rho$, $\nu=\Db(\rho u)$ be locally finite measures.
There are locally bounded Borel functions $u_1,u_2$, equal to
$u$ almost everywhere for $|\rho|\dd t\dd x$, such that for
every locally Lipschitz $\beta:\R\to\R$,
\begin{equation}\label{eq:states}
 \Db(\rho\beta(u))=\beta(u_1)\kappa+
                           \beta[u_1,u_2](\nu-u_1\kappa).
\end{equation}
\end{proposition}

\begin{proof}
We first prove the formula for $\beta\in C^1(\R)$ with its
classical derivative. On each relatively compact cylinder we
cut $\beta$ off outside a neighborhood of the essential range of $u$.
The map
\begin{equation}\label{eq:perspective}
 H(r,z)=r\beta(z/r)\quad(r\ne0),\qquad H(0,z)=0
\end{equation}
satisfies \eqref{eq:odd} and is Lipschitz, since its derivatives
off $r=0$ are bounded and it is continuous across that line.
By Theorem~\ref{thm:odd}, $\Db(\rho\beta(u))$ has a density
$q_\beta$ relative to $\lambda=|\rho|\dd t\dd x+|\kappa|+|\nu|$.
Write $q_i$ for $\beta(v)=v^i$, so that $q_0,q_1$ are the
densities of $\kappa,\nu$.

We use the cone argument of Subsection~\ref{s:median} with
\[
  W=\rho\Phi(t,u),\qquad
  \Phi(s,v)=(1,v,s,sv,v^2,v^3,\beta(v)).
\]
The two components containing time allow us to identify the states
at almost every point with respect to $|\rho|\dd t\dd x$. The
powers $v^2,v^3$ allow us to choose the states independently
of $\beta$.

On each cylinder $U$ of a countable relatively compact basis take
the cone of all real multiples of $\Phi(s,v)$ with $s$ in its
time interval and $|v|\le\|u\|_{L^\infty(U)}$. As $\Db(tw)=t\Db w+
w\dd t\dd x$, we have $\Db W\ll\lambda$. Hence at $\lambda$-a.e.\
$(t,x)$, shrinking $U$ to this point gives
\[
 r_j\Phi(s_j,v_j)-r'_j\Phi(s'_j,v'_j)
                   \longrightarrow\frac{\dd\Db W}{\dd\lambda}(t,x).
\]
Here $s_j,s'_j\to t$ and, along a subsequence, $v_j\to a$, $v'_j\to b$.
Writing $X_j,Y_j$ for the first two and the next two coordinates
of the difference we obtain
\[
 (s_j-s'_j)r_j(1,v_j)=Y_j-s'_jX_j
     \longrightarrow (1,u)\frac{\dd(\rho\dd t\dd x)}{\dd\lambda}.
\]
Replacing $s'_j$ by $s_j$ on the right of the equality gives
the same limit with $r'_j,v'_j$ in place of $r_j,v_j$.
Thus $a=b=u$ almost everywhere for $|\rho|\dd t\dd x$.
In the last coordinate use
\[
 r_j\beta(v_j)-r'_j\beta(v'_j)
    =\beta(v_j)(r_j-r'_j)+\beta[v_j,v'_j]\,r'_j(v_j-v'_j).
\]
The last factor $r'_j(v_j-v'_j)$ tends to $q_1-aq_0$, so
$q_\beta=\beta(a)q_0+\beta[a,b](q_1-aq_0)$, also for $a=b$.

For the second and third powers the same calculation gives
\[
 q_2=(a+b)q_1-abq_0,\qquad q_3=(a+b)q_2-abq_1 .
\]
If $\Delta=q_0q_2-q_1^2\ne0$, then
\[
 a+b=\frac{q_0q_3-q_1q_2}{\Delta},\qquad
 ab=\frac{q_1q_3-q_2^2}{\Delta}.
\]
We take $u_1,u_2$ to be the roots in increasing order, allowing a
repeated root, since the formula is symmetric in $a,b$.
If the determinant vanishes, $(q_1-aq_0)(q_1-bq_0)=0$. For
$q_0\ne0$ we may then take $u_1=u_2=q_1/q_0$. If $q_0=q_1=0$,
we take $u_1=u_2=u$.

We carry out this construction first with $\beta=0$, choosing
Borel representatives of $u$ and of the four densities. On
each cylinder of the basis the states are bounded by the
essential supremum of the absolute value of $u$ there, for
$\lambda$-a.e.\ point. We set them equal to zero on the countable
union of the exceptional sets. Repeating the argument for each
fixed $\beta\in C^1$ gives \eqref{eq:states} with the same states.

It remains to pass to locally Lipschitz functions. Only the
diagonal term involves the choice of a representative of the
derivative. Put $\xi=\mathbf1_{\{u_1=u_2\}}(\nu-u_1\kappa)$.
For a compact Lebesgue null set $K\subset\R$ choose smooth
$0\le f_j\le1$ equal to one on $K$ and supported within distance
$1/j$ of $K$. Apply \eqref{eq:states} to
$\beta_j(s)=\int_0^s f_j(v)\dd v$. Since $\beta_j\to0$ uniformly,
the left side tends to zero in distributions. The divided differences
are bounded by one and tend to zero off the diagonal. Thus the
right side tends to $\mathbf1_{\{u_1\in K\}}\xi$, which must vanish.
By inner regularity $(u_1)_\#(|\xi||_V)\ll\mathcal L^1$ for every
$V\Subset Q$ open. Mollification of a locally Lipschitz $\beta$
now gives \eqref{eq:states} by dominated convergence, with the
choice of derivative on null sets immaterial.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:renorm}]
Take $\rho=1$ and $u=w$. Both sources are absolutely continuous,
so $u_1=u_2=w$ almost everywhere for their variations.
Equation~\eqref{eq:states} reduces to \eqref{eq:renorm}.
\end{proof}

Notice that the two roots in the proof of the proposition can
coincide even when $\Delta\ne0$. For $\bsb=0$,
$\rho=1$ and $u=t$ we have $\lambda=2\dd t\dd x$ and
$(q_0,q_1,q_2,q_3)=\tfrac12(0,1,2t,3t^2)$. Thus $\Delta=-1/4$
and both roots equal $t$.

On the other hand, the formula may require two distinct values.
On the line let $\rho=1$ and
$\bsb=u=\sgn x$. Then $\nu=0$ and $\kappa=2\dd t\otimes\delta_0$.
At $x=0$ the choices $u_1=-1$, $u_2=1$ give
$\Db\beta(u)=(\beta(-1)+\beta(1))\dd t\otimes\delta_0$.
For $\beta(s)=s^2$ a single value $a$ would require $1=-a^2$.

We next give a consequence for normal traces. Let a Lipschitz
hypersurface $\Sigma$ divide an open cylinder
$U\Subset Q$ into $D_-$ and $D_+$, with unit normal $N=(N_t,N_x)$
pointing into $D_+$. If $\bsb,q$ are locally bounded and $\Db q$
is a locally finite measure, the Gauss--Green formula gives the
normal traces $j_\pm(q)$ of $q(1,\bsb)$ from $D_\pm$, both in
the direction $N$. They belong to $L^\infty_{\rm loc}(\Sigma,\mathcal H^d)$,
where $\mathcal H^d$ is Hausdorff measure, and satisfy componentwise in $U$
\[
 \Db(\mathbf1_{D_\pm}q)=\mathbf1_{D_\pm}\Db q
             \pm j_\pm(q)\,\mathcal H^d|_\Sigma .
\]
See \cite[Section~5.1.1 of the CVGMT version]{BianchiniBonicatto}
and Proposition~5.10 there for the scalar trace formula in $BD$.
Adding the two identities gives
$(\Db q)|_\Sigma=(j_+(q)-j_-(q))\,\mathcal H^d|_\Sigma$.
When $\Db q=0$ we write $j(q)$ for the common trace.

\begin{corollary}[Chain rule for normal traces]\label{cor:normal-traces}
Let $\bsb\in\BVBloc$ be locally bounded. For every locally bounded
$w$ with measure source and every Lipschitz map $H$ satisfying
\eqref{eq:odd} one has
\[
   j_\pm(H(w))=H(j_\pm(w))
                 \qquad\mathcal H^d\text{-a.e. on }\Sigma .
\]
In particular, let $\rho,w$ be as in Corollary~\ref{cor:weighted},
with $\rho\ge0$ and $|w|\le M\rho$ locally. For every locally
bounded Borel function $\beta$, the density $F$ in that corollary
satisfies
\[
 j(F)=
 \begin{cases}
 j(\rho)\,\beta\big(j(w)/j(\rho)\big),&j(\rho)\ne0,\\
 0,&j(\rho)=0
 \end{cases}
 \qquad\mathcal H^d\text{-a.e. on }\Sigma .
\]
\end{corollary}

\begin{proof}
Since $H$ is odd, reversing the orientation reduces the proof to
$j_+$. Keep $\bsb,w$ on $D_+$ and replace them on $D_-$ by
constants $v\in\R^d$, $z\in\R^k$. To check \eqref{eq:strain-hyp}
for the new field, mollify $\mathbf1_{D_+}$ in space and time to get
$\chi_\varepsilon$. On almost every time slice,
\[
 \B(D_x)\big(v+\chi_\varepsilon(\bsb-v)\big)
 =\chi_\varepsilon\B(D_x)\bsb+
 B\big((\bsb-v)\otimes\nabla_x\chi_\varepsilon\big)\dd x .
\]
Since $D_+$ has locally finite perimeter in $U$, the gradients
$\nabla_x\chi_\varepsilon$ are bounded in $L^1_{\rm loc}(U)$
uniformly in $\varepsilon$. The local bound on $\bsb$, lower
semicontinuity on almost every slice and Fatou's lemma give
\eqref{eq:strain-hyp} locally in $U$.

Put $\alpha_v=N_t+v\cdot N_x$. By Gauss--Green the source of
the modified density for the new field is
$\mathbf1_{D_+}\Db w+(j_+(w)-\alpha_v z)\,\mathcal H^d|_\Sigma$.
Applying Theorem~\ref{thm:odd} and restricting \eqref{eq:odd-bound}
to $\Sigma$ gives
\[
 |j_+(H(w))-\alpha_v H(z)|
       \le\Lip(H)|j_+(w)-\alpha_v z|.
\]
Outside a common null set this holds for $v=0,e_1,\ldots,e_d$
and all $z\in\mathbb Q^k$, hence for every $z$ by continuity.
Since $|N|=1$, at each such point some $\alpha_v$ is nonzero.
Take $z=j_+(w)/\alpha_v$ and use \eqref{eq:odd}.

For $\beta\in C_c^1(\R)$ apply the first formula to $(\rho,w)$
and the Lipschitz map \eqref{eq:perspective}. Since $\Db F=0$ by
Corollary~\ref{cor:weighted}, testing the resulting formula against
$\varphi\in C_c^1(U)$ gives
\[
 -\int_{D_+\cap\{\rho>0\}}\rho\,\beta(w/\rho)\,
       \partial_{\bsb}\varphi\dd t\dd x
 =\int_{\Sigma\cap\{j(\rho)\ne0\}}\varphi\,j(\rho)\,
       \beta\big(j(w)/j(\rho)\big)\dd\mathcal H^d .
\]
For fixed $\varphi$ the two sides are integrals of $\beta$
against finite signed measures on $\R$. Since these measures
agree on smooth test functions, the identity holds for every
bounded Borel $\beta$. For locally bounded $\beta$ we apply
the trace formula to $\beta\mathbf1_{[-n,n]}$. Locally the
density $F$ is unchanged for $n\ge M$, while the right-hand
side of the trace formula converges pointwise.
\end{proof}

\subsection{A common family of integral curves}
We now construct a family of integral curves, depending only on
the vector field, on which we can represent every locally bounded
density with a measure source. This construction requires no
positive reference density. In the interior of a curve the
source is a one-dimensional derivative. At almost every initial
or final point we must add the contributions of at most two
curves. Even two nonzero contributions may cancel.

We call a finite measure on integral arcs in $Q$ admissible if its
active marginals satisfy \eqref{eq:active} for some finite
constant. Both endpoints of each arc belong to $Q$. In particular,
every Lagrangian representation in the sense of
Definition~\ref{def:representation} of a nonnegative bounded
density compactly supported in $Q$ is admissible.

\begin{theorem}[Representation on a common family of curves]\label{thm:common-arcs}
There are a standard Borel space $Y$ of labels with a finite
measure $\Lambda$, open intervals $I_y=(\alpha_y,\omega_y)$
and an injective Borel map
\[
        P(y,t)=(t,\gamma_y(t)),\qquad y\in Y,\quad t\in I_y ,
\]
where $\gamma_y$ is an integral curve on compact subintervals
of $I_y$. The times $\alpha_y,\omega_y$ are Borel in $y$.
There are two Borel sets $\Sigma_+,\Sigma_-$ disjoint from
each other and from the image $\mathcal U$ of $P$, and a
finite positive measure $\sigma$ carried by their union.
For $\sigma$-a.e.\ $z$ there are one or two labels $y_i(z)$
and positive weights $\pi_i(z)$ summing to one. At $z\in\Sigma_+$
each of their curves starts at $z$, and at $z\in\Sigma_-$ each
ends at $z$, with an absolutely continuous extension to that
end. All these data can be taken Borel and depend only on the
field.

For every locally bounded $q$ with a locally finite source
$\nu=\Db q$, there is a unique density $G_q$ in these
coordinates, modulo $\dd\Lambda\dd t$-null sets, given by
\begin{equation}\label{eq:label-q}
           q\dd t\dd x=P_\#(G_q(y,t)\dd\Lambda(y)\dd t).
\end{equation}
Here and below each time integral is over $I_y$. For almost
every $y$, $G_q(y,\cdot)\in BV_{\rm loc}(I_y)$. We have
\begin{equation}\label{eq:inside}
 \nu|_{\mathcal U}=P_\#(\dd\Lambda\,D_tG_q),\qquad
 |\nu||_{\mathcal U}=P_\#(\dd\Lambda\,|D_tG_q|).
\end{equation}
At the indicated ends take the one-sided $BV$ traces from inside
the interval and set
\[
 r_i(q,z)=
 \begin{cases}
   \pi_i(z)G_q(y_i,\alpha_{y_i}+),&z\in\Sigma_+,\\
   \pi_i(z)G_q(y_i,\omega_{y_i}-),&z\in\Sigma_- .
 \end{cases}
\]
These limits exist $\sigma$-a.e., the functions $r_i$ are
locally integrable for $\sigma$ and
\begin{equation}\label{eq:at-ends}
             \nu|_{Q\setminus\mathcal U}
       =(\mathbf1_{\Sigma_+}-\mathbf1_{\Sigma_-})
                      \Big(\sum_i r_i(q,z)\Big)\sigma .
\end{equation}
If $q$ has compact support in $Q$, the zero extension of
$G_q(y,\cdot)$ belongs to $BV(\R)$ for almost every $y$ and
\begin{equation}\label{eq:end-mass}
 \int_Y\!\big(|G_q(y,\alpha_y+)|+|G_q(y,\omega_y-)|\big)\dd\Lambda(y)
        =\int_Q\sum_i |r_i(q,z)|\dd\sigma(z)<\infty.
\end{equation}
The equality in \eqref{eq:end-mass} holds separately for initial
and final traces, integrating on $\Sigma_+$ and $\Sigma_-$ respectively.
The formulas also hold for vectors of densities, with Euclidean
total variation.
\end{theorem}

The maps $q\mapsto G_q$ and $q\mapsto r_i(q,\cdot)$ are
linear on equivalence classes. The exceptional sets for their
representatives may depend on $q$. Neither the numbering of the
curves nor the normalization of their measure affects the formulas.
In the construction below we pay particular attention to the
endpoints, in order to account also for sources singular with
respect to space-time volume.

\subsection{Choice of the curves}

\begin{proof}[Proof of Theorem~\ref{thm:common-arcs}]
\step{Step 1. Arcs on fixed intervals}
For each nondegenerate closed interval $J\Subset(0,T)$ with
rational endpoints we choose an admissible law $\eta_J$ on arcs
defined on $J$ such that every other such law is absolutely
continuous with respect to it.

To this end, consider the marginal density at the midpoint of
$J$. We maximize the measure of its positivity set, using a
fixed finite measure equivalent to volume. We take a weighted
sum of a maximizing sequence of laws, with positive weights chosen
so that both the masses and the compression bounds are summable.
The positivity set of the resulting marginal density attains the
supremum. Adding any other law $\xi$ can therefore enlarge this
set only by a set of volume zero. Thus the midpoint marginal of
$\xi$ is absolutely continuous with respect to that of $\eta_J$.
It follows that $\xi\ll\eta_J$.
Indeed, by Proposition~\ref{prop:simultaneous}, evaluation at the
midpoint is injective on a Borel set of full $\xi+\eta_J$ measure
and its inverse is Borel by the Lusin--Souslin theorem.

Apply Proposition~\ref{prop:simultaneous} to an admissible sum
$\eta=\sum_J c_J\eta_J$, $c_J>0$. In the resulting full set take
Borel families $\Gamma_J$ of full $\eta_J$-measure. Discard also
the arcs whose value at some rational $s\in J^\circ$ lies where
the density of $(\ev_s)_\#\eta_J$ is zero. Thus on $\Gamma_J$
each such evaluation is a Borel isomorphism onto its image and
the corresponding marginal is equivalent to volume there.

\step{Step 2. Joining the arcs}
On the disjoint union of the $\Gamma_J$ we consider the equivalence
relation generated by identifying any two arcs whose open graphs
meet. For $J^\circ\cap K^\circ\ne\emptyset$, it suffices to compare
the positions at one fixed rational time in the intersection.
This identification is a partial Borel bijection preserving null
sets in both directions, by Step~1. The same holds for every finite
composition of these countably many maps.

The open graphs in each class form a single graph on an open
interval. Indeed, suppose we have joined a finite connected chain
of graphs and add another meeting it. On the overlap the set of
times of agreement is closed by continuity and open by simultaneous
non-branching. Since the overlap is an interval, the curves agree
throughout it. A finite covering argument shows that the resulting
curve is integral on compact subintervals. In particular, each
class contains at most one member of each $\Gamma_J$.
Take as label the member of the first such family in a fixed
enumeration. The label space $Y$ and label map $A$ are Borel
by the countable description above. Put $Y_J=A(\Gamma_J)$.
By Lusin--Souslin, $Y_J$ is Borel and the inverse of $A$ from
$Y_J$ to $\Gamma_J$ is Borel. This defines $P$ on
$\bigcup_J Y_J\times J^\circ$. The graphs are disjoint and
the endpoints of the time intervals depend measurably on the label.

\step{Step 3. The measure on the labels}
Let $\Lambda=A_\#\eta$, $\Lambda_J=A_\#\eta_J$. We claim that for
every admissible law $\xi$, almost every arc lies on a single
graph throughout its interior. Indeed, retain the arcs whose open
intervals contain $J$ and restrict them to $J$. The resulting law
is absolutely continuous with respect to $\eta_J$. Since we use
only countably many intervals, we may exhaust the interior of
almost every arc by such intervals. The label $A$ of the arc is
obtained by applying $P^{-1}$ at the first interior rational time
in a fixed enumeration and taking the label coordinate.
Agreement of the labels at all interior rational times is a Borel
condition and implies agreement on the interior by continuity.
We obtain
\begin{equation}\label{eq:dom-arc}
           A_\#\xi\ll\Lambda,\qquad \Lambda|_{Y_J}\sim\Lambda_J .
\end{equation}
For the second assertion, a null set in $\Gamma_J$ remains null
in every family after taking all its images under the countably
many compositions in Step~2. The converse follows from $c_J>0$.
In particular we may discard null sets of labels throughout.

\step{Step 4. Ends of curves}
Call an arc on $[\ell,r]$ a starting arc if $\ell=\alpha_{A(\gamma)}$.
By \eqref{eq:dom-arc} every admissible law of starting arcs
projects to a measure absolutely continuous with respect to $\Lambda$.
As in Step~1 we choose an admissible law $\eta_+$ of starting
arcs such that the projection of every other such law is absolutely
continuous with respect to its projection. Put
$B_+=\{\dd A_\#\eta_+/\dd\Lambda>0\}$.
Do the same at the final time, obtaining $\eta_-,B_-$.
For almost every $y\in B_+$ the curve extends absolutely
continuously to its left endpoint $e_+(y)\in Q$, since it agrees
near that endpoint with a starting arc. Define $e_-(y)$ similarly.
Both endpoint maps are Borel, as is seen by taking limits along
rational times. Set $\sigma_\pm=(e_\pm)_\#(\Lambda|_{B_\pm})$.
These measures are equivalent to the corresponding endpoint laws.

We first show that the distribution of the final points of any
admissible law is singular with respect to $\sigma_+$. Otherwise
we could couple its arcs with the starting arcs of $\eta_+$ over
a nonzero common submeasure of the two endpoint laws and concatenate
them. By \eqref{eq:active} the resulting law is admissible.
Almost every concatenated arc therefore lies on a single graph
throughout its interior. By injectivity this graph must be that
of the starting arc, which would then extend to earlier times
than its left endpoint. This proves the assertion and, in
particular, $\sigma_+\perp\sigma_-$.

On $\mathcal U$ write $p(P(y,t))=y$. We claim that
$p_\#(\sigma_+|_{\mathcal U})\perp\Lambda$. Otherwise, by the countable
cover and \eqref{eq:dom-arc}, there is a $J$ for which
$\xi=\sigma_+|_{P(Y_J\times J^\circ)}$ satisfies
$p_\#\xi\not\perp\Lambda_J$. Choose a nonzero common submeasure $\theta$.
Weight $\xi$ by $(\dd\theta/\dd(p_\#\xi))\circ p$ so that it
projects to $\theta$.
At each $P(y,t)$ we cut the unique arc of $\Gamma_J$ with label
$y$ at time $t$ and retain the portion preceding that time.
Before cutting, the law of the arcs is dominated by $\eta_J$,
since their label law is $\theta\le\Lambda_J$. After cutting, the
law is still admissible and its final points have a nonzero
distribution dominated by $\sigma_+$, contradicting the preceding
paragraph. For both signs we now discard the null sets of labels
carrying the singular projections.

Choose disjoint Borel carriers $\Sigma_\pm$ of $\sigma_\pm$
outside $\mathcal U$ and set $\sigma=\sigma_++\sigma_-$.
Disintegrate $\Lambda|_{B_\pm}$ with respect to $e_\pm$. We
claim that at almost every endpoint the conditional law is
concentrated on at most two labels.

To see this, first disintegrate the arc laws $\eta_\pm$ with
respect to the endpoint. Given the endpoint, sample three arcs
independently and integrate the product law over the endpoints.
Apply Theorem~\ref{thm:triple} to the resulting law, first
restricting to triples contained in a common closed time interval
$J\Subset(0,T)$ and then exhausting $(0,T)$. Since arcs agreeing on
an open interval have the same label, the probability of obtaining
three distinct labels is zero. To transfer this conclusion
to $\Lambda|_{B_\pm}$, write $A_\#\eta_\pm=f_\pm\Lambda|_{B_\pm}$
and let $K_z$ be the conditional law of $\Lambda|_{B_\pm}$ at $z$.
The conditional label law of $\eta_\pm$ is
$f_\pm K_z/\int f_\pm\dd K_z$. It is equivalent to $K_z$ for
$\sigma_\pm$-a.e.\ $z$, since $f_\pm$ is positive and integrable
with respect to $\Lambda|_{B_\pm}$.
To enumerate the atoms measurably, embed the label space as a
Borel subset of $[0,1]$ and take the least and greatest atoms
by rational cuts, counting a single atom just once. Denote
their probabilities by $\pi_i$.

\step{Step 5. The density on a curve}
First take $q$ with compact support in $Q$. Its positive and
negative parts have measure sources by Lemma~\ref{l:parts}.
Represent both parts as in Definition~\ref{def:representation}.
By \eqref{eq:dom-arc} we may disintegrate both laws over $\Lambda$,
absorbing the densities of their projections into the conditional
measures. We take the difference of these measures and project it
onto the pair of times $(\ell,r)$. This gives signed kernels
$\zeta_y$ with $\int\|\zeta_y\|\dd\Lambda<\infty$. Set
\[
           G_q(y,t)=\int\mathbf1_{(\ell,r)}(t)
                                    \dd\zeta_y(\ell,r).
\]
The occupation identities give \eqref{eq:label-q}. By injectivity
of $P$, $G_q$ is unique and for every smooth cutoff $\chi$
\begin{equation}\label{eq:lift-linear}
             G_{\chi q}=(\chi\circ P)G_q .
\end{equation}

Extended by zero to the line, $G_q$ has derivative
$\int(\delta_\ell-\delta_r)\dd\zeta_y$ and variation at most
$2\|\zeta_y\|$. Its right limit at the initial time equals
$\int\mathbf1_{\{\ell=\alpha_y\}}\dd\zeta_y$. Similarly, its
left limit at $\omega_y$ is the mass assigned to $r=\omega_y$.
These two traces vanish off $B_+$ and $B_-$ respectively, by
Step~4. The endpoint identities for the two signs of $q$ give
\[
 \nu=P_\#(\dd\Lambda\,D_tG_q|_{I_y})
      +(e_+)_\#\big(G_q(y,\alpha_y+)\,\dd\Lambda|_{B_+}\big)
      -(e_-)_\#\big(G_q(y,\omega_y-)\,\dd\Lambda|_{B_-}\big).
\]
Indeed, every endpoint strictly inside $I_y$ lies on the graph of
$\gamma_y$ by continuity. The three terms are mutually singular.
Injectivity of $P$ gives \eqref{eq:inside}. Disintegrating the two
traces gives \eqref{eq:at-ends}, and disintegrating their absolute
values separately gives \eqref{eq:end-mass}.
For a vector of densities we use the same labels for all
components. The variation of the kernel $\dd\Lambda\,D_tG_q$ is
$\dd\Lambda\,|D_tG_q|$. Indeed, by differentiation on intervals
we can take densities with respect to the sum of the component
variations. Their Euclidean norm gives the density of the total
variation.

For general $q$ use an exhaustion by smooth compactly supported
cutoffs equal to one on increasing open sets. For two such cutoffs
\eqref{eq:lift-linear} gives
$G_{\chi\chi' q}=(\chi\circ P)G_{\chi' q}=(\chi'\circ P)G_{\chi q}$.
Thus the densities agree wherever both cutoffs equal one and define $G_q$ on the
domain of $P$, with $G_{\chi q}=(\chi\circ P)G_q$ a.e.
If $\chi=1$ on an open set $V$, the two time derivatives agree
on the open set $\{t\in I_y:P(y,t)\in V\}$ for almost every $y$.
At an indicated end in $V$ the traces also agree by continuity
of the extended curve. Thus \eqref{eq:inside} and \eqref{eq:at-ends}
hold on $V$, with local integrability of the absolute traces by
\eqref{eq:end-mass}.
One-sided averages give Borel versions of all the traces.
\end{proof}

The construction also applies on $(0,T)\times\T^d$. In Step~4
the conclusion on triples holds on the torus by the same proof
as Theorem~\ref{thm:triple}, omitting localization. In Step~5
use a finite nonnegative partition of unity subordinate to
coordinate balls. Represent the two signs of each localized
density in its chart and sum the occupation and signed endpoint
identities. The arcs stay in the corresponding chart by the
support property in Definition~\ref{def:representation}.

\section{Regular Lagrangian flows and compactness}\label{sec:full-flow}
Let $M=\T^d$ or $\R^d$. Throughout this section we assume
\eqref{eq:strain-hyp} on $[0,T]$ for every compact $K\subset M$
and, on $\R^d$, the growth condition \eqref{eq:forward-growth}.
All the results stated on $[0,T]$ hold also on closed subintervals.
For solutions of the continuity equation we use the representatives
of Definition~\ref{def:cauchy}. On the torus we apply the local chain
rules by lifting the equation to Euclidean balls.

\subsection{Nonnegative solutions and complete flows}
\label{subsec:complete-flows}

For a nonnegative supersolution we follow the mass present at the
initial time. In the case of a solution this suffices to recover
the whole measure at every time.

\begin{lemma}[Nonnegative solutions and supersolutions]
\label{lem:flow-representation}
Let $q\ge0$ be bounded and weakly-$*$ continuous in time with
$\Db q\ge0$. There is a Borel map $y\mapsto X(\cdot,0,y)$
into the space of continuous paths, assigning an integral curve
starting at $y$ to $q_0\dd y$-a.e.\ $y$, such that
\[
                (X_{t,0})_\#(q_0\dd y)\le q_t\dd x
                       \qquad(0\le t\le T).
\]
If $\Db q=0$, equality holds. Moreover, we may replace the
starting time $0$ by any $s\in[0,T]$ and the equality still holds
on the whole interval. In this case the bounded nonnegative
solution with datum $q_s$ is unique.

In both cases the map is unique up to a set of initial measure
zero. There is a Borel set of full initial measure such that
paths starting from distinct points of this set never meet.
\end{lemma}

\begin{proof}
We extend $\bsb$ by zero to $(-1,T+1)$. On each side of the
original interval we extend $q$ by its weak trace at the
corresponding endpoint, keeping it constant in time.
The extension still satisfies $\Db q\ge0$. Indeed, by weak
continuity, cutting off the test functions in time produces no
additional source at $0,T$. We apply Theorem~\ref{thm:common-arcs}
in the larger cylinder and write $a$ for the label,
$E_t(a)=\gamma_a(t)$ and $\mathcal P(a,t)=(t,E_t(a))$.

By \eqref{eq:label-q}, \eqref{eq:inside} and injectivity,
$G_q(a,\cdot)$ is nonnegative and nondecreasing for almost
every $a$. On $I_a\cap(-1,0)$ it is constant. Denote this
constant by $c(a)$, setting it equal to zero if the intersection
is empty. If $\Db q=0$, we take instead for $c(a)$ the constant
value on the whole of $I_a$. By averaging we obtain a Borel
representative of $c$, finite a.e.\ by local bounded variation.
In particular, $c\dd\Lambda$ is $\sigma$-finite.

We claim that almost every curve with positive weight is defined
on the whole extended interval. We first rule out escape to
infinity. Since $G_q\ge c$, on $\R^d$ we obtain from \eqref{eq:label-q}
\[
 \int c(a)\int_{I_a}F(t,E_t(a))\dd t\dd\Lambda(a)
                      \le\|q\|_\infty\|F\|_1 .
\]
Here we extend $F,g$ by zero. By \eqref{eq:forward-growth}
the derivative of $\log(1+|E_t|)$ is integrable for almost every
label with $c>0$. Hence the curve is bounded and its speed is
integrable, so it extends continuously to both ends of its
interval of definition. On the torus the same conclusion follows
directly by taking $|\bsb|$ in place of $F$.

It remains to show that $I_a=(-1,T+1)$ for almost every such
label. By \eqref{eq:at-ends} the weighted final traces vanish,
since they are nonnegative and contribute with a negative sign to
a nonnegative measure. The initial traces vanish at negative
times, and at all times if $\Db q=0$. The corresponding traces
of $G_{\chi q}=(\chi\circ\mathcal P)G_q$ therefore vanish for
every smooth compactly supported cutoff $\chi$.
Applying \eqref{eq:end-mass} separately at the two ends, with
cutoffs supported at negative times for the initial traces when
$\Db q\ne0$, we obtain the same vanishing property along almost
every curve. If a curve with $c>0$ had an endpoint in the larger
open cylinder, a cutoff equal to one near this point would give
a trace of at least $c(a)$. At the left endpoint such a cutoff
is admissible since $\alpha_a<0$ when $\Db q\ne0$ and $c(a)>0$.
Choosing the cutoffs along a countable exhaustion proves the claim.

It follows that $(E_t)_\#(c\dd\Lambda)\le q_t\dd x$ for a.e.\ $t$,
with equality at almost every negative time and, for a solution,
at almost every time. We can now remove the exceptional sets
of times by weak continuity. Indeed, for any smooth
compactly supported test function the derivative of
$\phi(E_t)$ is integrable with respect to $c\dd\Lambda\dd t$
by \eqref{eq:label-q} and $c\le G_q$. Integrating from a time
at which the inequality holds gives continuity of the pairing
even when the total mass is infinite. In particular, we have
equality at $0$.

Finally, take $s=0$, or any $s\in[0,T]$ in the case of a
solution. By the Lusin--Souslin theorem, $E_s$ has a Borel
inverse on the image of the set of complete curves with $c>0$.
We set $X(\cdot,s,y)=E_\cdot(E_s^{-1}(y))$ on this image and
take constant paths elsewhere. The curves in the construction
cannot meet, by injectivity at every time.

To prove uniqueness, we pair the paths of two such maps starting
from the same point and integrate with respect to $q_s\dd y$
on bounded sets. Both marginals have bounded compression, so the
no-splitting property implies that the paired paths coincide
almost everywhere. Applying this argument to two solutions with
the same datum, we obtain equality of their path maps and hence
of the solutions.
\end{proof}

\begin{corollary}[Complete reference flows]\label{cor:full-flow}
Suppose $\Db\rho=0$ with $0<c\le\rho\le C$. Then for every
$s\in[0,T]$ there is a unique two-sided regular Lagrangian flow
starting at $s$, with compression constant at most $C/c$, and
\begin{equation}\label{eq:flow-density}
           (X_{t,s})_\#(\rho_s\dd y)=\rho_t\dd x .
\end{equation}
For every fixed $s,t,v$ one has $X_{v,t}\circ X_{t,s}=X_{v,s}$
and $X_{t,s}^{-1}=X_{s,t}$ a.e. For every $w_s\in L^\infty(M)$
there is a unique bounded solution of $\Db w=0$ with this datum.
The quotient $w_t/\rho_t$ belongs to
$C([0,T];L^p_{\mathrm{loc}}(M))$ for $1\le p<\infty$.
If $\diver_x\bsb$ is a measure of finite variation on
$(0,T)\times K$ for each compact $K$, the same continuity
property holds for $w_t$.
In all cases we have
\begin{align}
   w_t\dd x&=(X_{t,s})_\#(w_s\dd y),\label{eq:flow-signed}\\
   (w_t/\rho_t)\circ X_{t,s}&=w_s/\rho_s
                         \quad\text{a.e.}\label{eq:flow-ratio}
\end{align}
\end{corollary}

\begin{proof}
By weak continuity the bounds on $\rho$ hold at every time.
Lemma~\ref{lem:flow-representation} applied to $\rho$ gives
\eqref{eq:flow-density} and hence the compression bound. Pairing
this flow with any other flow on bounded sets of initial points
gives uniqueness by the no-splitting property.
We may use the same Borel set of complete curves for all starting
times. Its image at time $s$ has full measure since $\rho_s\ge c$,
and on this image the identities for composition and inversion
follow from $X_{t,s}=E_t\circ E_s^{-1}$.

By bounded compression the pushforward in \eqref{eq:flow-signed}
has a bounded density even when the datum is not integrable.
Integrating the derivative of a test function along the paths
shows that this density solves the continuity equation. The
inverse formula and \eqref{eq:flow-density} give
\eqref{eq:flow-ratio}. To prove uniqueness, we add $A\rho$
to each of two bounded solutions with the same datum, choosing
$A$ large enough to make both sums nonnegative. We can then
apply the uniqueness assertion of the lemma.

To prove strong continuity, take $m=\rho$, or $m=1$ when
$\diver_x\bsb$ is a measure as in the statement. Set $u_t=w_t/m_t$.
Applying Theorem~\ref{thm:odd} to $(m,w)$ with
\eqref{eq:perspective} and $\beta(z)=z^2$ cut off beyond the
range of $u$ gives
\[
              |\Db(m u^2)|\le C|\Db m|.
\]
By Subsection~\ref{subsec:criterion} the measure on the right
has no atoms in time. The pairing of $m u^2$ with any smooth
compactly supported spatial test function therefore has a
continuous representative, since its distributional derivative
is an atomless measure.

We now check that at every $a\in[0,T]$ the weak trace is
$m_a u_a^2$. To this end we keep the functions on one side of
$a$, extending $\bsb$ by zero and $(m,w)$ by $(m_a,w_a)$ on
the other side. Since the weak traces agree, the extension
introduces no source at $a$. The preceding estimate then gives
continuity of the pairings across $a$ and identifies the trace.
This argument applies also at both ends of the interval. Thus for
$0\le\chi\in C_c^\infty(M)$,
\[
 \int\chi m_t|u_t-u_a|^2\dd x
 =\int\chi(m_tu_t^2-2w_tu_a+m_tu_a^2)\dd x
 \longrightarrow0\qquad(t\to a)
\]
by weak-$*$ continuity. The lower bound on $m$ and boundedness
of $u$ give the claim for every finite $p$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rlf}]
Take $\rho=1$ in Corollary~\ref{cor:full-flow}. The representation
and norm identities follow from \eqref{eq:flow-ratio} and volume
preservation of $X_{s,t}$.
\end{proof}

\subsection{Forward flows under a one-sided divergence bound}

A lower bound on the divergence in the sense of measures gives
a supersolution depending only on time. This suffices to construct
a forward flow even when the divergence has a positive singular part.

\begin{theorem}[One-sided divergence bound]\label{thm:one-sided}
Assume that $\diver_x\bsb_t\ge-\lambda(t)\dd x$ for a.e.\ $t$,
where $0\le\lambda\in L^1(0,T)$. For $0\le s<T$ there is a unique
forward regular Lagrangian flow on $[s,T]$ starting at $s$, with
\[
 (X_{t,s})_\#\dd y\le K_{s,t}\dd x,\qquad
 K_{s,t}=\exp\left(\int_s^t\lambda(u)\dd u\right).
\]
For every $0\le f\in L^\infty(M)$ there is a unique bounded
nonnegative solution of $\Db q=0$ on $[s,T]$ with datum $f$.
For each $t\in[s,T]$,
\[
 q_t\dd x=(X_{t,s})_\#(f\dd y),\qquad
 \|q_t\|_\infty\le K_{s,t}\|f\|_\infty .
\]
In particular the mass is conserved for integrable data.
\end{theorem}

\begin{proof}
On $[s,T]$ the function $q_t(x)=K_{s,t}$ satisfies
\[
       \Db q=K_{s,t}\big(\diver_x\bsb+\lambda(t)\dd t\dd x\big)\ge0 .
\]
Indeed, the lower bound implies that the divergence is a measure,
and the identity follows by testing on spatial slices.
Applying Lemma~\ref{lem:flow-representation} to this supersolution
gives the flow and the stated compression bound. The no-splitting
property gives uniqueness. By integrating the derivative of a
test function along the paths we see that the pushforward in
the statement has a density solving the equation with datum $f$.
The same lemma gives uniqueness among bounded nonnegative solutions.
\end{proof}

\subsection{Measure sources along the reference flow}

Fix a bounded nonnegative solution $\rho$ of $\Db\rho=0$.
We label its paths by their position at time $s$ as in
Lemma~\ref{lem:flow-representation}. We choose a jointly Borel
representative of the weak-$*$ traces $\rho_t$ by taking the
upper limit of the spatial averages over balls of radii $1/n$.
No positive lower bound on $\rho$ is required. We set
\[
 \dd\lambda(y)=\rho_s(y)\dd y,\qquad P(y,t)=(t,X_{t,s}(y)).
\]
If $0<c\le\rho\le C$, a change of variables along $X$ gives
\[
 J(y,t)=\frac{\rho_s(y)}{\rho_t(X_{t,s}(y))},\qquad
        (X_{t,s})_\#(J(\cdot,t)\dd y)=\dd x .
\]
For $BV$ vector fields with a transported density, the time
derivative of the Jacobian was studied in
\cite[Theorem~1.1]{BianchiniDeNitti}. To allow the reference
density to vanish, we use $\lambda$ as the measure on the
labels and differentiate the ratio of the given density to the
reference density along each path.

\begin{corollary}[Measure sources along the reference flow]
\label{cor:volume-factor}
Let $I\subset(0,T)$ be an open interval, let
$q\in L^\infty_{\mathrm{loc}}(I\times M)$ vanish a.e.\ on
$\{\rho=0\}$, and put
\[
                h_y(t)=(q/\rho)(P(y,t)),
\]
with the quotient set to zero on the vacuum. Then $\nu=\Db q$
is a locally finite measure on $I\times M$ if and only if
$h_y\in BV_{\mathrm{loc}}(I)$ for $\lambda$-a.e.\ $y$ and
\begin{equation}\label{eq:label-local}
 \int_M |D_t h_y|\big(\{t\in I:P(y,t)\in K\}\big)\dd\lambda(y)
             <\infty\qquad(K\subset I\times M\text{ compact}).
\end{equation}
In this case
\begin{equation}\label{eq:label-variation}
       \nu=P_\#(\dd\lambda(y)\,D_t h_y),\qquad
       |\nu|=P_\#(\dd\lambda(y)\,|D_t h_y|).
\end{equation}
\end{corollary}

We interpret both pushforwards locally by restricting the kernels
to $P^{-1}(K)$ for compact $K\subset I\times M$.
When $0<c\le\rho\le C$, the same identities hold with $\dd y$
in place of $\dd\lambda(y)$ and
$Q_y(t)=J(y,t)q(t,X_{t,s}(y))$ in place of $h_y$.
In particular, taking $q=1$ gives a criterion for
$\diver_x\bsb$ to be a measure and, in this case, expresses the
divergence and its total variation in terms of $D_tJ$.

\begin{proof}
We use Borel representatives. By Lemma~\ref{lem:flow-representation},
\[
 P_\#(\dd\lambda(y)\dd t)=\rho\dd t\dd x,\qquad
 P_\#(h_y(t)\dd\lambda(y)\dd t)=q\dd t\dd x .
\]
Thus, up to a negligible set of times, $h_y$ is independent of
the chosen representatives for $\lambda$-a.e.\ $y$. It is locally
integrable on $I$ for almost every label. Indeed, we apply the
first identity to the absolute value of the quotient on a
countable exhaustion by compact cylinders and use the boundedness
of each path.

We use the family of curves constructed in the proof of
Lemma~\ref{lem:flow-representation} for the extension of $\rho$, so
$G_\rho=c(a)$ and $(E_s)_\#(c\dd\Lambda)=\lambda$.
If $\nu$ is locally finite, apply \eqref{eq:label-q} to
$\chi q$ for $\chi\in C_c^\infty(I\times M)$, extended by zero.
By injectivity and the vacuum assumption its density vanishes on
$c=0$, and on $c>0$ it is
\[
 G_{\chi q}(a,t)=c(a)\chi(\mathcal P(a,t))h_{E_s(a)}(t)
                   \quad\text{a.e. on } I .
\]
Thus $h_{E_s(a)}$ has bounded variation on every compact time
interval on which the cutoff is one in a neighborhood of the
graph of the curve. Choosing cutoffs equal to one on successive
sets of an open exhaustion, we cover every compact segment of
the graph. The endpoint terms for $\chi q$ vanish by
\eqref{eq:end-mass}, since $G_{\chi q}$ is zero on labels with $c=0$
and supported away from the ends on complete curves with $c>0$.
For each compact $K$ we choose $\chi=1$ in a neighborhood of
that set. Then \eqref{eq:inside} gives both \eqref{eq:label-local}
and \eqref{eq:label-variation} after relabeling the curves by $E_s$.

Conversely, under the conditions on the paths, integration by
parts gives, for $\psi\in C_c^1(I\times M)$,
\[
 -\iint q\,\partial_{\bsb}\psi\dd t\dd x
   =-\iint h_y(t)\frac{\dd}{\dd t}\psi(P(y,t))\dd t\dd\lambda(y)
   =\iint\psi(P(y,t))\dd(D_th_y)(t)\dd\lambda(y).
\]
The first integral converges absolutely by local integrability
of $\bsb$ and local boundedness of $q$. The second equality
follows from the absolute continuity of $t\mapsto\psi(P(y,t))$
and \eqref{eq:label-local}. To check measurability of the kernels
$D_t h_y$ and $|D_t h_y|$ it suffices to use a countable dense
family of smooth test functions of time. Hence $\nu$ is a locally
finite measure, and the first part of the proof gives both identities.
\end{proof}

\subsection{Compactness of regular Lagrangian flows}

We conclude with the compactness problem for flows discussed in
\cite[Section~1.2]{BianchiniBonicatto} and
\cite[Section~7.3]{AmbrosioDeLellisMaly}. Uniform bounds on the
time integrals of the local spatial norms, on the compression
constants and on the growth data give convergence in measure
locally at every time along a single subsequence. If, in addition,
the vector fields converge weakly in $L^1$, the whole sequence
of flows converges locally in measure with respect to the uniform
distance on paths. For stability under weak convergence see also
\cite[Theorem~6.2 and Remark~6.3]{ACF2015}.

In what follows, local $L^1$ bounds and weak convergence refer
to the cylinders $(0,T)\times D$ with $D\subset M$ bounded and
open. On the torus we include $D=M$.

\begin{theorem}[Compactness of regular Lagrangian flows]
\label{thm:full-compactness}
Suppose that for each such $D$
\begin{equation}\label{eq:flow-compact-cost}
 H_D:=\sup_j\int_0^T\left(\int_D|\bsb_j|\dd x
              +|\B(D_x)(\bsb_j)_t|(D)\right)\dd t<\infty .
\end{equation}
On $\R^d$ assume \eqref{eq:forward-growth} with
$\sup_j(\|F_j\|_1+\|g_j\|_1)<\infty$. Let $X_j$ be the corresponding
regular Lagrangian flows on $[0,T]$ with common starting time $s$
and $\sup_j C(X_j)\le K<\infty$.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item A subsequence of $X_j(t,s,\cdot)$ converges locally in
measure for every $t\in[0,T]$. The same subsequence converges
locally in measure in space and time.
\item If $\bsb_j\rightharpoonup\bsb$ weakly in $L^1$ on each
of these cylinders, then $\bsb$ admits a unique regular Lagrangian
flow $X$ on $[0,T]$ starting at $s$. For every bounded Borel set
$A\subset M$,
\begin{equation}\label{eq:full-uniform-compactness}
 \int_A\min\{1,d_\infty(X_j(\cdot,s,y),X(\cdot,s,y))\}\dd y
               \longrightarrow0 .
\end{equation}
If the flows on $[0,T]$ are given for every starting time $s$
with the same compression bound $K$, the convergence in
\eqref{eq:full-uniform-compactness} is uniform in $s\in[0,T]$.
\end{enumerate}
On the torus, or on $\R^d$ for uniformly bounded vector fields,
one has $L^1$ convergence on bounded sets in \textup{(i)} and
the minimum with one may be omitted in \textup{(ii)}.
\end{theorem}

In particular, the existence of the flows and the uniform
compression bound follow from the existence of solutions $\rho_j$ with
$\mathcal D_{\bsb_j}\rho_j=0$ and $0<c\le\rho_j\le C$
independently of $j$, by Corollary~\ref{cor:full-flow}.

\begin{proof}
\step{Weak convergence of the vector fields}
We first prove \textup{(ii)}, allowing the starting times to
vary with $s_j\to s$. This will enable us to deduce the first
assertion by a change of time.

By lower semicontinuity and Subsection~\ref{subsec:criterion}
the limit vector field satisfies \eqref{eq:strain-hyp} on $[0,T]$.
On $\R^d$ it also satisfies \eqref{eq:forward-growth}. Indeed,
we take vague limits of $F_j\dd t\dd x$ and $g_j\dd t$ along
a subsequence. Testing the growth inequality against nonnegative
compactly supported functions and using weak lower semicontinuity
on the left, we obtain the required bound by taking the absolutely
continuous parts of the limiting measures.

For a bounded Borel set $A$ let $P_j$ be the law of
$X_j(\cdot,s_j,y)$ under $\mathbf1_A\dd y$. We first show
that these measures are tight. On $\R^d$, integrating the
derivative of $\log(1+|X_j|)$ along the paths gives
\[
 \int\sup_t\log(1+|\gamma(t)|)\dd P_j
 \le\int_A\log(1+|y|)\dd y+K\|F_j\|_1+|A|\|g_j\|_1 .
\]
Thus, up to a set of arbitrarily small mass, the paths stay in
a bounded open set $D$ independent of the index of the sequence.
On the torus we take $D=M$. By uniform integrability of the
vector fields we can choose $R_m$ so that the function
\[
 \int_0^T (|\dot\gamma|-R_m)_+\dd t
\]
has integral at most $2^{-2m}$ over these paths with respect
to each $P_j$. Indeed, by bounded compression this integral is
bounded by $K\int_0^T\int_D(|\bsb_j|-R_m)_+\dd x\dd t$.
By Chebyshev's inequality, outside a further set of mass at
most $\sum_{m\ge n}2^{-m}$, the oscillation of each path on
intervals of length $\delta$ is bounded by
$\inf_{m\ge n}(R_m\delta+2^{-m})$. This common modulus of
continuity gives tightness by the Arzel\`a--Ascoli theorem.

Let $P$ be any narrow limit along a subsequence. By
Lemma~\ref{l:limit} it is concentrated on integral curves of
$\bsb$ and has compression at most $K$, also at the two ends
of the interval by continuity. Since evaluation is jointly
continuous in the path and the time, $s_j\to s$ gives
$(\ev_s)_\#P=\mathbf1_A\dd y$.
By Proposition~\ref{prop:simultaneous}, evaluation at $s$ has a
Borel inverse $y\mapsto X(\cdot,s,y)$ on sets of full measure.
The no-splitting property gives uniqueness of this map. Applying
the construction on increasing balls, we therefore obtain maps
which agree a.e.\ on the overlaps and define a regular Lagrangian
flow with compression at most $K$ by monotone convergence.

It follows that the laws of $(y,X_j(\cdot,s_j,y))$ on $A$
converge narrowly, along the whole sequence, to the law of
$(y,X(\cdot,s,y))$. This implies convergence in measure of
the path maps, as in \cite[Lemma~6.6]{ACF2015}. Indeed, by
Lusin's theorem we can discard a subset of $A$ of arbitrarily
small measure so that the remaining set is compact and the
limit map is continuous there.
Among pairs with initial point in this compact set, those for
which the uniform distance from the limiting path is at least
$\varepsilon$ form a closed set of zero measure for the limit
law. The conclusion follows by narrow convergence.

This proves \eqref{eq:full-uniform-compactness} for converging
starting times. When flows are given for every starting time,
we apply the same result to the constant sequence of vector
fields $\bsb$ with starting times $s_j\to s$. Uniformity now
follows from the triangle inequality and compactness of $[0,T]$.

\step{Change of time}
To prove \textup{(i)} we change the time variable so as to bound
the local spatial norms uniformly in time. We put $D_m=B_m$ on
$\R^d$ and $D_m=M$ on the torus, and set
\[
 h_j(t)=1+\sum_{m\ge1}
    \frac{2^{-m}\|(\bsb_j)_t\|_{BV^\B(D_m)}}{1+H_{D_m}},
 \qquad
 \sigma_j(t)=\frac{\int_0^t h_j(v)\dd v}{\int_0^T h_j(v)\dd v}.
\]
Since $\int_0^T h_j\le T+1$ and the integrands are bounded below
by one, the inverses $t_j$ are uniformly Lipschitz. The changes of
time and their inverses map null sets to null sets, and
$t_j'=(\int_0^T h_j)/(h_j\circ t_j)$ a.e.
The fields $v_j(\tau,x)=t_j'(\tau)\bsb_j(t_j(\tau),x)$ satisfy
\[
      \|v_j(\tau)\|_{BV^\B(D_m)}
                   \le (T+1)2^m(1+H_{D_m})
\]
a.e. The growth data transform in the same way and their integrals
are unchanged. Applying Lemma~\ref{l:profile} on larger balls, or
using the usual $BV$ bound in dimension one, we obtain local
$L^p$ bounds for some $p>1$. We may therefore extract a subsequence
converging weakly in $L^1$ on every bounded cylinder.

By Helly's theorem, followed by a diagonal argument on the
countable set of discontinuities of the limit, we may assume that
$\sigma_j(t)\to\sigma(t)$ for every $t$. The reparametrized flows
$Y_j(\tau,y)=X_j(t_j(\tau),s,y)$ start at $\sigma_j(s)$ and have
the same compression bound as the original flows. By the first
step, applied with these starting times, they converge locally in
measure to a map $Y$ with respect to the uniform distance on paths.
The continuity of the limiting paths then gives
\[
     X_j(t,s,\cdot)=Y_j(\sigma_j(t),\cdot)
        \longrightarrow Y(\sigma(t),\cdot)
                  \quad\text{locally in measure for every }t .
\]
Integrating the truncated distance in $t$ and using dominated
convergence gives the space-time assertion. On the torus the
distance is bounded. On $\R^d$, if $|\bsb_j|\le L$ a.e., bounded
compression and Fubini's theorem imply that almost every trajectory
starting in $B_R$ remains in $\overline B_{R+LT}$. In both cases
we obtain the stated $L^1$ conclusions.
\end{proof}

\section*{Acknowledgements}

The research was supported by the National Natural Science Foundation of China (Grant No.\ 12501282).

\section*{AI Disclosure}
During the preparation of this manuscript, the author used OpenAI's ChatGPT (Astra 6.2) to assist with mathematical discussions, preliminary examination of arguments, language editing, and LaTeX formatting. The author takes full responsibility for the mathematical correctness, originality, and final content of the manuscript.

\end{document}